\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=linkred,
    urlcolor=urlgreen,
    pdftitle={Commuting families of Hadamard matrices 4: Fourier deformations},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{question}[theorem]{Question}

\ifdefined\pdfinfoomitdate
    \pdftrailerid{}
\fi

\title{Commuting families of Hadamard matrices\\4: Fourier deformations}
\author{T. Banica and S. Pineda Montoya}
\date{}

\begin{document}
\postdisplaypenalty=10000

\maketitle

\begin{abstract}
How can we change the phases of a Fourier matrix while keeping its rows orthogonal and the new matrix commuting with the old one? For the cyclic matrix of order $p^k$, a first order direction comes from an actual deformation precisely when it passes a quadratic test. In this case multiplying the phases along the direction already gives a commuting family. The local solutions form a finite union of pieces of affine tori. We describe their intersections, count the maximal tori and compute the $C^*$-algebra generated by the relative unitaries for odd $p$. For cyclic orders with at most $3$ distinct prime factors we prove that local isolation modulo scalars is equivalent to squarefreeness. For symmetric deformations the equivalence holds at all cyclic orders. We also obtain a sharp square root estimate for the distance to the scalar orbit in the isolated cases.
\end{abstract}

\begingroup
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{-2pt}
\tableofcontents
\endgroup

\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Let us start with the $2$ Fourier matrices of order $9$. In the usual cyclic matrix $F_9$ multiply the entry at $(i,j)$ by a phase $z$ whenever neither index is divisible by $3$. We obtain a circle of complex Hadamard matrices, all commuting with one another. Can we introduce a second independent parameter, keeping the first row and column fixed?

The answer is no. In fact our circle gives all the nearby solutions commuting with $F_9$, with this normalization. If we start instead with $F_3\otimes F_3$, even the circle disappears. Yet a simple permutation of the columns of the latter matrix puts it on a $3$-dimensional dephased commuting torus.

Thus the ordering of the rows and columns, immaterial in the usual equivalence problem for Hadamard matrices \cite{tz}, matters a great deal here. For another instance of this phenomenon, concerning the multiplicative order of Fourier matrices, see \cite{perm}.

In order $9$ a smooth family of pairwise commuting Hadamard matrices can have dimension $6$, counting scalars \cite{comm2}. What if we prescribe a Fourier matrix $F$? In \cite{eigen} we asked how large a smooth family of Hadamard matrices through $F$ can be if each member commutes with $F$. We answer this question for all cyclic prime powers. Requiring the members to commute with one another leaves the maximum unchanged.

The defect \cite{tzdef} counts infinitesimal phase directions, described in Fourier coordinates in \cite{defect,first}. Nicoara and White \cite{nw} realize a basis of directions by separate analytic deformations. Commutation with $F$ imposes an extra equation.

Even after imposing commutation to first order we find $6$ directions at $F_9$ and $9$ at $F_3\otimes F_3$, including scalars. The corresponding actual dimensions are $3$ and one.

What prevents a first order solution from giving a family? At a prime power the answer can be read on certain rectangular pieces of the matrix. To first order, we can add a row phase and a column phase on such a rectangle. For an actual deformation commuting with the Fourier matrix we must choose between them. Once these choices are made, the conditions on the small arguments of the entries are linear. This is what we mean below by a piece of an affine torus.

\begin{samepage}
\begin{theoremA}
Near the cyclic Fourier matrix $F_{p^k}$, with $p$ prime, the complex Hadamard matrices commuting with it form a finite union of pieces of affine tori through it. Each torus is pairwise commuting. Every pairwise commuting subset of the union lies on a single such torus.
\end{theoremA}
\end{samepage}

At $F_{27}$ there are $4$ maximal tori, each of dimension $7$. $2$ of them meet in dimension $5$ or $3$. There is a simple operator algebra behind this geometry. Normalize the Fourier matrix to a unitary $U$, and to each nearby normalized Hadamard matrix $H$ commuting with $U$ associate the relative unitary $HU^*$. Write $A_U$ for the $C^*$-algebra these unitaries generate.

\begin{samepage}
\begin{theoremB}
At an odd prime power $p^k$, with $h=[k/2]$, we have
$$A_U\simeq \mathbb C\oplus\bigoplus_{j=1}^h M_{p^{k-2j}}(\mathbb C)^{\oplus(p^2-1)/4}.$$
The largest dimension of a smooth commuting family through $U$ is the complex dimension of a maximal abelian subalgebra of $A_U$.
\end{theoremB}
\end{samepage}

At order $27$ there are $2$ copies of $M_3(\mathbb C)$ besides the scalar summand. In each copy we have $2$ distinguished orthonormal bases, mutually unbiased. The $2$ independent choices of basis account for the $4$ tori. We will also count the tori for powers of $2$, where even their dimensions can differ.

What happens when the order has several prime factors? There is a simple way to construct deformations whenever the order is divisible by a square greater than $1$. The converse problem leads to a quadratic equation on the Fourier coefficients of a limiting direction. This equation makes sense without assuming the existence of a differentiable curve.

\begin{samepage}
\begin{theoremC}
If $N$ has at most $3$ distinct prime factors, $F_N$ is locally isolated modulo scalars among the complex Hadamard matrices commuting with it if and only if $N$ is squarefree. Among symmetric matrices this equivalence holds for every $N$.
\end{theoremC}
\end{samepage}

Under symmetry a suitable choice of Fourier coefficient gives a sum of squares. In the general case cancellations can occur, and even the order $30$ problem requires some care. The first open case here is $210$. There the linearized equations leave $440$ parameters, and we do not know whether a single nonscalar one survives.

The paper is organized as follows. Sections 1-2 concern the Fourier coordinates and the infinitesimal dimension. Sections 3-4 describe the prime power deformations. In Sections 5-7 we compute the generated algebra at odd prime powers and study the dimensions, numbers and intersections of the tori at all prime powers. Sections 8-10 concern quadratic obstructions and isolation. Section 11 deals with the problem at order $210$ and Section 12 describes the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Fourier matrices and deformations}

Let us fix the order of the rows and columns. We are going to multiply the entries of a Fourier matrix by phases, keeping the rows orthogonal. We also ask that the resulting matrix commute with the original Fourier matrix. A permutation of the columns alone preserves the first condition and can destroy the second.

We use the cyclic Fourier matrix $F_N=(w^{xy})$ with $w=e^{2\pi i/N}$ and its tensor products. In general let $V$ be a finite abelian group of order $N$. Choose a symmetric Fourier matrix of $V$ and write $\beta(x,y)$ for its entries. Its rows are the characters of $V$, each occurring once, labeled so that $\beta(x+x',y)=\beta(x,y)\beta(x',y)$. By symmetry the same rule holds on columns. We keep this choice of matrix throughout each calculation.

Dividing a complex Hadamard matrix by $\sqrt N$ gives a flat unitary, that is, a unitary with all entries of modulus $1/\sqrt N$. Put
$$F_{xy}=\beta(x,y),\qquad U=\frac{F}{\sqrt N},\qquad C=U\circ E,$$
where $\circ$ denotes entrywise multiplication. We also exponentiate phase arrays entry by entry, so $(e^{ix})_{ij}=e^{ix_{ij}}$. To describe a nearby Hadamard matrix we want $E$ unimodular, $C$ unitary and $CU=UC$. A family of solutions is called commuting if its members commute pairwise. In a dephased family the first row and column stay fixed, so $E(0,y)=E(x,0)=1$. Keeping $CU=UC$ and $|E(x,y)|=1$ while dropping unitarity of $C$ gives the larger problem of Fourier eigenarrays considered in \cite{eigen}.

There are $2$ convenient ways of recording the change from $U$ to $C$. The entrywise quotient $E$ records the new phases. The ordinary product $CU^*$ compares the new rows with the old rows. The former should have unimodular entries and the latter should be unitary. Let us pass from one description to the other.

Expand the array $E$ in characters and associate a matrix to each array by
$$E(x,y)=\sum_{u,v\in V}e_{uv}\beta(x,u)\beta(y,v),\qquad \mathcal L(E)=(U\circ E)U^*.$$
The constant array $1$ goes to the identity. Multiplication by a character of $y$ translates the row of $U$, so that the basis character indexed by $(u,v)$ goes to the operator
$$W_{uv}h(x)=\beta(x,u)h(x+v).$$
These operators form a basis, since multiplying the entries by those of $U$ and multiplying the resulting matrix by $U^*$ are invertible operations.

For the cyclic matrix put $M_u h(x)=w^{xu}h(x)$ and $T_v h(x)=h(x+v)$. Thus $W_{uv}=M_u T_v$. Since $T_v M_u=w^{uv}M_u T_v$, conjugation by the Fourier matrix gives
$$U W_{uv} U^*=T_u M_{-v}=w^{-uv}M_{-v}T_u$$
and we see where the phase in the next formula comes from.

\begin{samepage}
\begin{proposition}\label{prop:fourier}
The equation $CU=UC$ is equivalent to
$$e_{-v,u}=\overline{\beta(u,v)}e_{uv}.$$
In particular $E(-x,-y)=E(x,y)$. For a real array $A$ the linearized Hadamard condition on $U\circ e^{itA}$ at $t=0$ is Fourier support of $A$ on the set $\beta(u,v)=1$.
\end{proposition}
\end{samepage}

\begin{proof}
Summing a character gives $U^2h(x)=h(-x)$. Direct multiplication gives
$$UW_{uv}U^*=\overline{\beta(u,v)}W_{-v,u},\qquad W_{uv}^*=\beta(u,v)W_{-u,-v}.$$
The first identity applied to $\mathcal L(E)$ proves the first assertion. $2$ turns have phase product $1$. For the last assertion, $\mathcal L(e^{itA})=I+it\mathcal L(A)+O(t^2)$ must be unitary to first order. This means $\mathcal L(A)$ is self-adjoint. Since the coefficients of $A$ at opposite frequencies are conjugate, the second identity gives exactly the support condition.
\end{proof}

We use $R(u,v)=(-v,u)$ for the quarter-turn. At the linearized level, imposing commutation on top of the Hadamard condition makes the Fourier coefficients constant on the $R$-orbits in the allowed support. The difficulty is that entrywise exponentiation mixes frequencies.

\section{Infinitesimal dimensions}

We start with the real arrays $A$ for which $H_t=U\circ e^{itA}$ satisfies
$$H_tH_t^*=I+O(t^2),\qquad H_tU-UH_t=O(t^2).$$
Write $d_1(U)$ for the dimension of this space, including the constant array. Ordinary row and column changes need not preserve commutation. We recall the count from \cite{eigen}.

Thus we can compute the dimension by looking at the entries equal to $1$ in the unnormalized Fourier matrix. Mark their positions and identify a marked position with its successive quarter-turns $(u,v),(-v,u),(-u,-v),(v,-u)$. Each resulting set will count once, including those with fewer than $4$ positions.

\begin{samepage}
\begin{proposition}\label{prop:count}
For the normalized symmetric Fourier matrix $U=(\beta(x,y)/\sqrt N)$ of a finite abelian group $V$ of order $N$ put
$$X=\{(u,v)\in V^2:\beta(u,v)=1\},\qquad V[2]=\{u\in V:2u=0\}.$$
Then the infinitesimal dimension is
$$d_1(U)=\frac{|X|+|X\cap V[2]^2|+2|\{u\in V[2]:\beta(u,u)=1\}|}{4}.$$
This is the number of quarter-turn orbits in $X$.
\end{proposition}
\end{samepage}
\begin{proof}
The first order equations require the Fourier coefficients to vanish off $X$ and to be constant on the orbits of $R(u,v)=(-v,u)$. The half-turn gives simultaneous inversion, so that coefficients on opposite frequencies are equal. Reality makes them conjugate as well. Thus each orbit supplies one arbitrary real coefficient. The fixed points of the half-turn are the pairs in $V[2]^2$, and a quarter-turn fixes $(u,u)$ precisely when $2u=0$. Counting fixed points in $X$ gives the formula.
\end{proof}

For the cyclic matrix write $d_1(N)$ for this number. Each $u$ admits $\gcd(u,N)$ choices of $v$ with $uv=0\ (N)$, as in the ordinary defect calculation \cite{first}.

\begin{samepage}
\begin{corollary}
For every $N$ we have
$$d_1(N)=\frac14\left[\sum_{u\in\mathbb Z_N}\gcd(u,N)+c_N\right],\qquad
c_N=\begin{cases}
3&N\text{ odd},\\
5&N=2\ (4),\\
8&N=0\ (4).
\end{cases}$$
Here $c_N$ sums the fixed point counts for the $3$ nonidentity rotations.
\end{corollary}
\end{samepage}
\begin{proof}
For odd $N$ only the origin is fixed by any of the $3$ nonidentity rotations. For even $N$ the extra element of order $2$ is $N/2$. Its square vanishes modulo $N$ exactly when $4\mid N$, giving respectively $3$ or $4$ fixed pairs for the half-turn and $1$ or $2$ for each quarter-turn.
\end{proof}

Let $D$ denote the largest real dimension of a smooth pairwise commuting family through the prescribed matrix. How much is lost in going from $d_1$ to $D$? The value $D=3$ at $F_9$ was obtained in \cite{eigen}. We count scalars throughout.
$$\begin{array}{c|rrrrrrrr}
 &F_6&F_9&F_3\otimes F_3&F_{16}&F_{27}&F_{30}&F_{105}&F_{210}\\
\midrule
d_1&5&6&9&14&21&35&147&440\\
D&1&3&1&7&7&1&1&?
\end{array}$$
For $F_3\otimes F_3$ we use the dot product on $\mathbb Z_3^2$. There are $9$ pairs with $u=0$ and $3$ possible $v$ for each of the $8$ nonzero $u$. This gives $(33+3)/4=9$. For squarefree $N$ the sum of the greatest common divisors is $\prod_{p\mid N}(2p-1)$ by the Chinese remainder theorem. The program \texttt{algebra.py}, run by \texttt{check.py}, also counts the orbits directly.

There is already a warning at a single odd prime $p$. All frequencies lie on the $2$ axes. The infinitesimal arrays are exactly $g(i)+g(j)$ with $g$ real and even. These give honest Hadamard deformations by multiplying rows and columns by phases. Commutation, however, has so far been imposed only to first order.

\section{Prime power deformations}

Take $V=\mathbb Z_{p^k}$ and $\beta(i,j)=w^{ij}$ with $N=p^k$. The usual choice is $w=e^{2\pi i/N}$. Any primitive $N$th root works in Sections 3-7, and these choices give all symmetric Fourier matrices with the stated character labeling on $V$. For local questions put $H_x=U\circ e^{ix}$, with $x=(x_{ij})$ real and small. In this notation $H_0=U$. Let $T$ denote the real space of arrays with Fourier support in $ab=0\ (N)$. This is the ordinary linearized space from \cite{first}.

For example, at $N=9$ consider the $3$ columns numbered $0,3,6$, with all $9$ rows. On this rectangle we require the difference between any $2$ rows of the argument array to be constant along the columns. We make the same test on the $2$ translates of this rectangle and on the $3$ transposed rectangles. Here is the general form of this test.

\begin{samepage}
\begin{lemma}\label{lem:rect}
An array belongs to $T$ if and only if it is the sum of a row function and a column function on each rectangle
$$i=i_0\ (p^t),\qquad j=j_0\ (p^{k-1-t}),\qquad 0\le t<k.$$
The functions are allowed to depend on the rectangle.
\end{lemma}
\end{samepage}

\begin{proof}
On a rectangle the condition is the vanishing of the mixed difference of steps $p^t,p^{k-1-t}$. These steps generate the $2$ coordinate cosets, so vanishing for the indicated steps implies vanishing for all steps within the rectangle. Comparing with the values on one row and one column gives the asserted decomposition.

Explicitly, fix $(l,m)$ in the rectangle. The mixed difference at $(i,j)$ gives $x_{ij}=x_{im}+x_{lj}-x_{lm}$. This is the required sum of a function of $i$ and a function of $j$.

On the frequency $(a,b)$ the mixed difference has multiplier
$$(w^{a p^t}-1)(w^{b p^{k-1-t}}-1).$$
Write $\nu(0)=k$ and otherwise let $\nu$ be the exponent of $p$ in a nonzero residue. The multiplier is nonzero for some $t$ precisely when $\nu(b)\le t\le k-1-\nu(a)$ is possible, that is, when $ab\ne0\ (N)$.
\end{proof}

For prime powers Tadej and \.Zyczkowski \cite{tzdef} constructed an affine family of dimension equal to the dephased defect. Restoring the $2N-1$ phase parameters gives the following local description. See also Barros e S\'a and Bengtsson \cite{higher}. We give a direct proof using the rectangles.

\begin{samepage}
\begin{theorem}\label{thm:ordinary}
The matrices $H_x$ with $x\in T$ are flat unitaries and
$$\dim_{\mathbb R}T=\sum_{a\in\mathbb Z_N}\gcd(a,N)=p^k+k(p-1)p^{k-1}.$$
Every flat unitary sufficiently close to $U$ is of this form with $x$ small.
\end{theorem}
\end{samepage}

\begin{proof}
Take different rows $i,l$ and put $t=\nu(i-l)$. The preceding lemma makes $x_{ij}-x_{lj}$ constant in each class of $j$ modulo $p^{k-1-t}$. In such a class the character $w^{(i-l)j}$ sums to zero, since its ratio along the class has order $p$. This proves orthogonality.

The kernel of the differential of the real and imaginary parts of the row equations at zero is $T$ by Proposition~\ref{prop:fourier}. Choose independent differential rows spanning the row space. Their equations define a manifold near zero by the implicit function theorem. It contains $T$ and has the same dimension, so $T$ fills a neighborhood of zero in that manifold. Adding the remaining equations leaves the same local locus.

Every frequency $a$ admits $\gcd(a,N)$ choices of $b$. The count of frequencies is the real dimension because the support is closed under negation. The term $a=0$ contributes $N$ and each of the $k$ other valuation classes contributes $(p-1)p^{k-1}$.
\end{proof}

\subsection*{Imposing commutation}

The ordinary Hadamard condition has become an additive condition on the logarithm of the phase table. Commutation imposes a linear equation on the table itself. To use these $2$ facts together, we first recover a symmetry of the logarithm.

Let $P$ be the orthogonal projection retaining just the frequencies of $T$, extended complex linearly. It commutes with complex conjugation and with rotation, since the support has both symmetries.

\begin{samepage}
\begin{lemma}
For $x\in T$ sufficiently small, $H_x$ commutes with $U$ if and only if $x$ is rotation invariant and $e^{ix}$ belongs to the complexification of $T$.
\end{lemma}
\end{samepage}

\begin{proof}
Write $E=e^{ix}$. Proposition~\ref{prop:fourier} implies that $P E$ is rotation invariant because the multiplier on the retained frequencies equals one. Taking imaginary parts makes $P\sin x$ invariant. On $T$ the map $x\to P\sin x$ commutes with rotation and has differential the identity at zero. It is injective on some rotation invariant ball about zero. Thus $x$ is invariant there. Its exponential is invariant as well, so every nonzero Fourier coefficient of $E$ must have multiplier one. Conversely these $2$ conditions give precisely the Fourier coefficient identity for commutation.
\end{proof}
We now have to apply the rectangle test twice, to the arguments $x_{ij}$ and to the phases $e^{ix_{ij}}$. On a rectangle where $x_{ij}=a_i+b_j$ the latter table has rank $1$. Its mixed difference factors, and this is where the alternatives in the next theorem come from.

\begin{samepage}
\begin{theorem}\label{thm:rectangle}
Near $U$ the commuting solutions are characterized by the following $2$ conditions on $x$.
\begin{enumerate}
\item We have $x_{ij}=x_{-j,i}$.
\item On each rectangle of Lemma~\ref{lem:rect}, the array depends only on the row or only on the column.
\end{enumerate}
Fix one of the $2$ choices on every rectangle and denote the resulting linear space by $L$. For arbitrary $x,y\in L$ we have
$$H_xH_y^*=H_{x-y}U^*.$$
In particular the whole torus associated to $L$ is pairwise commuting.
\end{theorem}
\end{samepage}

\begin{proof}
On one rectangle write $x_{ij}=a_i+b_j$. For the exponential to be additively separable we need
$$(e^{ia_i}-e^{ia_l})(e^{ib_j}-e^{ib_m})=0$$
for all pairs of rows and columns. One of the exponential factors must be constant as a function of its index, and the small logarithm on the rectangle then depends on only one variable. Conversely the $2$ conditions force both $x$ and its exponential to have the required Fourier support, even without the smallness assumption.

For the product, compare rows $i,l$. If $i=l$ the entries agree directly. Otherwise use the classes of columns modulo $p^{k-1-\nu(i-l)}$. On each rectangle where $y$ is prescribed to depend only on the column we may replace $y_{lj}$ by $y_{ij}$. Where the prescribed dependence is on the row, the character sum vanishes on both sides because both phase arrays are constant across the class. Summing proves the identity.

With $V_x=H_xU^*$ this says $V_xV_y^*=V_{x-y}$. Since $V_0=I$, the map $x\to V_x$ is a representation of the additive group of $L$. Its image commutes with $U$ and is abelian, proving the assertion for the $H_x$. The conditions defining $L$ are equalities of entries, so exponentiating gives a torus, with one circle for each free class of entries.
\end{proof}

We have found a finite collection of affine tori containing every individual solution near $U$. To understand the geometry we have to remove repetitions and decide when $2$ solutions can belong to a common torus.

\section{Commuting tori}

A direct search over the choices in Theorem~\ref{thm:rectangle} gives many repeated spaces. At order $p$ there is just one rectangle, the entire array. At order $p^2$ there are $2p$ rectangles. Already at order $p^3$ there are $3p^2$, yet each phase still has only $2$ indices. We count the dimensions by keeping track of the digits of the $2$ indices which can be used simultaneously.

It helps to display a matrix in a different order. Sort the rows by their residue modulo $p$, then within each class by their residue modulo $p^2$, and continue. Do the same for the columns. The residue conditions now select ordinary rectangular blocks. This reordering is only for viewing the array of arguments.

A box of type $(r,s)$ is specified by
$$i=a\ (p^r),\qquad j=b\ (p^s),\qquad r+s\le k.$$
At its entrance in the construction we require the array in this box to depend only on $i$ modulo $p^{k-s}$ and $j$ modulo $p^{k-r}$. This holds in the starting box $(0,0)$. Write $d=k-r-s$. If $d=0$ the array is constant in the box. In a box with $d>0$, say that the top row digit is active if there are $2$ rows equal modulo $p^{k-s-1}$ with different values in some common column. Use the analogous convention for the columns.

For example, at $k=3$ the box $i=1\ (p)$, $j=0\ (p)$ has $d=1$. Inside it the only digits which can still matter are the next digits of $i,j$. A cut in the row direction separates the values of the first of these digits, and a column cut separates the values of the second.

\begin{samepage}
\begin{lemma}
For an array satisfying Theorem~\ref{thm:rectangle}, at most one top digit can be active in a box. If the box is preserved by $R$, both digits are inactive.
\end{lemma}
\end{samepage}

\begin{proof}
Suppose $2$ rows give the indicated difference. Use the rectangle with $t=k-s-1$ and the given column residue modulo $p^s$. The difference persists on every column of the box and each of the $2$ rows is constant across the box. A difference in the top column digit would similarly persist on every row, including these $2$, which is impossible. Rotation interchanges the roles of the $2$ digits.
\end{proof}

If the top row digit is inactive, fix one further low column digit, producing $p$ boxes of type $(r,s+1)$. The dependence condition is exactly what we need on entering each child. If the top column digit is inactive we may instead refine the rows. Make a choice on one box in each orbit, then use its rotated choices on the other boxes. Inversion preserves either choice. On a rotation invariant box with $d\ge2$ we can prescribe both next low digits, since neither top digit is active. This gives $p^2$ children. With $d=1$ such a box is already constant and we stop there.

\begin{samepage}
\begin{theorem}\label{thm:refinement}
Starting with the entire array, refine the residue boxes as above until $d=0$ or the stopping rule applies. A choice of one real value on each orbit of terminal boxes gives a solution space as in Theorem~\ref{thm:rectangle}. Every sufficiently small solution arises in this way, for at least one choice of refinements.
\end{theorem}
\end{samepage}

\begin{proof}
The preceding lemma gives the construction for a given array. Conversely every descendant of a box $(r,s)$ prescribes at most $k-s$ digits of $i$ and $k-r$ digits of $j$, because its $2$ precisions sum to at most $k$. Thus arbitrary terminal values satisfy the dependence rule at each earlier box.

Fix one test rectangle of type $(t,k-1-t)$. It stays in a single box at each step until a refinement asks for a digit it does not prescribe. If the extra digit is a row digit, the new row precision is $t+1$, so on each child the value depends on $j$ only modulo $p^{k-t-1}$. These digits are fixed on the test rectangle. The value there therefore depends only on the row. The same argument applies when the extra digit is a column digit. A simultaneous refinement cannot exceed both precisions, since its $2$ precisions sum to at most $k$. If the process stops earlier the value is constant. This proves the test on every rectangle, with the choice independent of the actual assigned values. Rotation invariance holds by construction.
\end{proof}

The dimension for a chosen refinement is the number of orbits of terminal boxes. Dephasing removes an orbit whenever one of its boxes meets an axis. The axes here are the sets $i=0$ and $j=0$, so a box meets the axes exactly when at least one of its $2$ prescribed residues is zero.

\subsection*{A square and a cube}

The first simultaneous cut gives a particularly short solution at a prime square. We use the unnormalized Fourier matrix in the next formula to make the phases visible.

\begin{samepage}
\begin{corollary}
For every prime $p$, the Hadamard matrices near $F_{p^2}$ commuting with it are exactly the nearby members of the single torus
$$(C_Q)_{xy}=(F_{p^2})_{xy}\,Q_{\bar x,\bar y},\qquad Q_{ij}=Q_{-j,i},\qquad \bar x=x\bmod p.$$
For odd $p$ its dimensions before and after dephasing are $(p^2+3)/4$ and $(p-1)^2/4$. For $p=2$ these numbers are $3$ and one.
\end{corollary}
\end{samepage}
\begin{proof}
After the simultaneous refinement both residues have been prescribed and the remaining depth is zero. For odd $p$ the origin is fixed and all other orbits have length $4$. Dephasing leaves precisely the orbits avoiding the axes. For $p=2$ the rotation interchanges the $2$ off-diagonal cells and fixes both diagonal cells.
\end{proof}

In order $9$ the dephased table and the corresponding family are
$$Q=\begin{pmatrix}1&1&1\\1&z&z\\1&z&z\end{pmatrix},\qquad
(C_Q)_{xy}=e^{\frac{2\pi i xy}{9}}Q_{\bar x,\bar y},\qquad z\in\mathbb T.$$
For a general prime $p$, write $x=r+pu$ and $y=s+pv$ with $0\le r,s,u,v<p$. With rows indexed by $(r,u)$ and columns by $(v,s)$ we have
$$(F_{p^2})_{xy}Q_{rs}=(F_p\otimes_{Q'} F_p)_{ru,vs},\qquad Q'_{rs}=e^{\frac{2\pi i rs}{p^2}}Q_{rs}.$$
Thus in this ordering we recover a right Di\c t\u a deformation \cite{dit}.

At an odd prime cube the same simultaneous cut leaves one digit free. The box at the origin must be constant. In a noncentral orbit of length $4$ we are free to read another row digit or another column digit, copying this choice by rotation. In particular at order $27$ there are $2$ independent choices, one for each of the orbits represented by $(1,0)$ and $(1,1)$ modulo $3$. Can solutions making opposite choices still commute?

\section{The generated algebra}

At order $9$ all sufficiently small solutions commute with one another. At order $27$ the solutions on one torus need not commute with the solutions on another. How can one see, on the Hilbert space itself, which choices are compatible?

Let $U$ be a flat unitary. For a flat unitary $H$ commuting with $U$, consider the relative unitary $HU^*$. Multiplication by $U^*$ takes the distinguished point to the identity and preserves the commutation relation between any $2$ solutions.
\begin{samepage}
\begin{definition}
The local algebra at $U$ is the unital $C^*$-algebra
$$A_U=C^*(HU^*\mid H\text{ flat unitary},\ HU=UH,\ \|H-U\|<\varepsilon)$$
for sufficiently small $\varepsilon>0$.
\end{definition}
\end{samepage}

Indeed, as $\varepsilon$ decreases these are nested subspaces of $M_N(\mathbb C)$, hence stabilize. A commuting family gives an abelian subalgebra of $A_U$. There is no reason in general why arbitrary unitaries $V$ in that subalgebra should give flat matrices $VU$.

We return to $U=F_{p^k}/\sqrt{p^k}$ and $H=U\circ E$. Recall that $\mathcal L(E)=HU^*$. There is a simple interpretation of the residue boxes. Prescribing a row residue restricts the position of a vector. Prescribing a column residue does the same for its Fourier transform.

For instance, on functions on $\mathbb Z_{p^k}$, restricting the Fourier transform to frequencies divisible by $p^s$ amounts to averaging translates by multiples of $p^{k-s}$. If $r+s\le k$, these translations stay in a fixed residue class modulo $p^r$. This explains why the position and frequency projections in the next calculation commute.

\begin{samepage}
\begin{lemma}\label{lem:compression}
Let $B$ be the box $i=a\ (p^r)$, $j=b\ (p^s)$, with $d=k-r-s\ge0$. If $P_{a,r}$ projects onto the coordinates $i=a\ (p^r)$ and $Q_{b,s}=UP_{b,s}U^*$, then
$$\mathcal L(\mathbf{1}_B)=P_{a,r}Q_{b,s}$$
is an orthogonal projection of rank $p^d$. On its range, the $2$ refinements to full precision, using only row digits or only column digits, give $2$ orthonormal bases which are mutually unbiased.
\end{lemma}
\end{samepage}
\begin{proof}
The formula follows by multiplying $U$ on the left and right by the coordinate projections. The entries of $Q_{b,s}$ vanish unless the $2$ indices agree modulo $p^{k-s}$, by summing a character. Thus $Q_{b,s}$ commutes with $P_{a,r}$. Its diagonal is constant, equal to $p^{-s}$, so the trace of the product is $p^{k-r-s}$. Projections of boxes in a partition are mutually orthogonal since they sum to $I$.

Take refinements $c=a\ (p^r)$ modulo $p^{k-s}$ and $e=b\ (p^s)$ modulo $p^{k-r}$. Both refined projections have rank $1$. Absorbing the coarse projections into the finer ones and using cyclicity gives
$$\operatorname{Tr}(P_{c,k-s}Q_{b,s}P_{a,r}Q_{e,k-r})=\operatorname{Tr}(P_{c,k-s}Q_{e,k-r})=\frac{1}{p^d}.$$
This is the squared absolute value of each change of basis entry.
\end{proof}

Consider first $d=1$. If $2$ nonscalar unitaries diagonal in opposite bases commute, take one nonzero proper spectral projection from each, of ranks $l,m$. Their product has trace $lm/p$ by the lemma. This is impossible, since commuting projections have a projection as product. This explains the incompatibility of the $2$ choices at a prime cube. At greater depth the same quotient with denominator $p^d$ can be integral. We need to look at the first digit where the choices conflict.

\subsection*{A smaller Fourier matrix in each box}

The issue here is compatibility. A phase array might admit several descriptions by successive cuts, for instance when it is constant on a large box. Given several commuting matrices, we want to make the same choices of cuts for all of them. The reason we can do so is that, inside each box, multiplication is governed by a Fourier matrix of smaller order.

\begin{samepage}
\begin{theorem}\label{thm:common}
A set of matrices belonging to the union of the refinement tori at $F_{p^k}$ is pairwise commuting precisely when it is contained in a single refinement torus. The same assertion holds after dephasing.
\end{theorem}
\end{samepage}

\begin{proof}
Consider a box $B$ of type $(r,s)$, with residues $a,b$ and $d=k-r-s$. Write $i=a+p^r x$, $j=b+p^s y$. At entrance, each of the phase factors $E$ on this box is a function of $x,y$ modulo $p^d$. The Fourier calculus on this smaller square is exact. Indeed put $\xi=w^{p^{r+s}}$, a primitive $p^d$th root, and
$$T_{uv}=\mathcal L(\mathbf{1}_B\,\xi^{ux+vy}).$$
Here the column index of the operator is a physical index. Write $D_m h(i)=w^{mi}h(i)$ and $S_n h(i)=h(i+n)$. Then
$$T_{uv}=w^{-p^sua-p^rvb} P_{a,r}Q_{b,s}D_{p^su}S_{p^rv}.$$
Indeed multiplication by the row character acts on the left of $\mathcal L$ and multiplication by the column character acts on the right. Both operators commute with both coarse projections. Consequently
$$T_{uv}T_{u'v'}=\xi^{vu'} T_{u+u',v+v'}.$$
The operators are linearly independent by invertibility of $\mathcal L$. In particular the summand on this box is supported on the range of $P_{a,r}Q_{b,s}$. The projections of the boxes in any current partition are orthogonal, since they are projections with sum the identity.

The restricted function on a box has Fourier support in $uv=0\ (p^d)$. In fact each test rectangle of the smaller square lifts to a test rectangle with precisions $r+t,s+d-1-t$ of Theorem~\ref{thm:rectangle}. Its restriction depends on one variable, so all its mixed differences on the rectangle vanish. At $d>0$ activity of the top row digit is thus equivalent to a nonzero Fourier coefficient at $(u,0)$ for some unit $u$ modulo $p^d$. Likewise column activity uses $(0,v)$ with $v$ a unit. All the activity tests apply directly to the phases, since they only compare values for equality.

Suppose now that $2$ members have conflicting activities on this box. In the product of the $2$ restricted operators the coefficient at $(u,v)$ can come only from the $2$ unit axes. Indeed the first output being a unit forces one input to have unit first coordinate, so its other coordinate vanishes. The same holds in the second output. By the last digit test a member with one activity lacks the other. Consequently the coefficient in the commutator is the product of the $2$ nonzero coefficients times $1-\xi^{uv}$, up to sign. It cannot vanish.

For pairwise commuting matrices $H$ the relative operators $HU^*$ commute too. Starting with the entire square and compressing to the current blocks therefore rules out conflicting activities at every step. We can choose one refinement for the whole set, rotating the choice and using the simultaneous rule on invariant boxes. This proves the forward implication. The converse follows from Theorem~\ref{thm:rectangle}, and the same construction preserves every frozen value.
\end{proof}

Smallness was needed to identify all nearby solutions with points of the union. The compatibility argument works on the full tori. For example, $2$ entire tori commute element by element precisely when they are contained in one refinement torus.

\subsection*{The odd prime powers}

Taken together the $2$ choices on a box generate a full matrix algebra on its range. The quarter-turn determines which boxes have to be considered together.

\begin{samepage}
\begin{theorem}\label{thm:algebra}
For an odd prime $p$, let $U=F_{p^k}/\sqrt{p^k}$, $h=[k/2]$ and $q=(p^2-1)/4$. Then
$$A_U\simeq\mathbb C\ \oplus\ \bigoplus_{j=1}^h M_{p^{k-2j}}(\mathbb C)^{\oplus q}.$$
The first summand acts with multiplicity $p^{k-2h}$ and each of the other summands with multiplicity $4$. The largest dimension of a commuting manifold through $U$ equals the complex dimension of a maximal abelian subalgebra of $A_U$.
\end{theorem}
\end{samepage}
\begin{proof}
Follow the box containing the origin. At step $j$ its simultaneous cut produces $p^2$ children of depth $k-2j$. One still contains the origin. The others form $q$ orbits of length $4$ since $p$ is odd. Continue cutting only the central child until its depth is zero or one. There the phase is constant. The corresponding projections give a fixed orthogonal decomposition independent of the choices made away from the origin.

Each relative unitary preserves these blocks by the formula for $T_{uv}$. Conjugation by $U$ carries the projection of one box to the projection of its quarter-turn. Indeed the Fourier support of its indicator satisfies $uv=0\ (p^k)$, so conjugation simply rotates the frequencies. The relative unitary commutes with $U$. Its $4$ restrictions on an orbit are therefore determined by one of them, up to fixed unitary identifications. This gives the inclusion in the displayed algebra.

Conversely, we may give an entire orbit a common phase close to one and leave all other entries unchanged. Subtracting $I$ from the relative unitary and dividing by the phase difference gives the projection onto that orbit. The same applies to the final central box. On a noncentral representative we may choose either of the $2$ full refinements in Lemma~\ref{lem:compression} and transport it by rotation. Varying one phase at a time gives both systems of rank $1$ projections on the representative, repeated on its $3$ translates. They generate the full matrix algebra. Indeed if $P_i,P_j$ are from the first basis and $Q$ from the second, then $P_iQP_j$ is a nonzero multiple of the corresponding matrix unit. Since different orbits can be varied independently, this proves equality.

In a commuting manifold the nearby relative unitaries are simultaneously diagonalizable within each summand. Thus the real dimension is at most
$$1+q\sum_{j=1}^h p^{k-2j}.$$
It is attained by choosing one full refinement on each representative, with independent phases on all its terminal boxes and one further phase at the origin. This proves the last assertion.
\end{proof}

For instance the algebra at order $9$ is $\mathbb C^3$. At order $27$ it is
$$A_U\simeq\mathbb C\oplus M_3(\mathbb C)\oplus M_3(\mathbb C).$$
The $3$ dimensions which occur here have different meanings. The algebra has dimension $19$, a maximal abelian subalgebra has dimension $7$, and the center has dimension $3$. Each of the $2$ matrix summands comes with $2$ distinguished bases, giving $4$ choices in all.

The program \texttt{algebra.py} checks the $2$ systems of projections in small orders and computes the dimensions generated by their matrix units.

\section{Dimensions and intersections}

How large are the tori through the cyclic Fourier matrix, and how much of one torus can we see inside another? We count a parameter each time we can choose a phase independently. With the first row and column fixed, every phase occurring on either axis must be one.

For example, at order $9$ a phase table on residues modulo $3$ has $3$ quarter-turn orbits. The origin is one, the other points on the axes form another, and the remaining $4$ points form the last. Dephasing fixes the first $2$ phases and leaves the third free. Thus $D=3$ and $D_0=1$ in the notation below.

\begin{samepage}
\begin{theorem}\label{thm:dimensions}
Let $N=p^k$, with $p$ prime and $k\ge1$, and put $h=[k/2]$. The largest real dimensions $D,D_0$ of smooth commuting families through $F_N$, respectively before and after dephasing, are given by
$$\begin{array}{c|cc}
 &D&D-D_0\\
\midrule
p\text{ odd},\ k\text{ even}&\frac{p^k+3}{4}&1+\frac{h(p-1)}{2}\\[3pt]
p\text{ odd},\ k\text{ odd}&\frac{p^k-p+4}{4}&1+\frac{h(p-1)}{2}\\[3pt]
p=2,\ k\ge2&2^{k-2}+h+1&1+h\\
p=2,\ k=1&1&1
\end{array}$$
The same maxima hold for families commuting with $F_N$ even without pairwise commutation. Pairwise commuting affine families attain both maxima.
\end{theorem}
\end{samepage}

\begin{proof}
By Theorem~\ref{thm:rectangle} the small phase arrays of all solutions commuting with $F_N$ form locally a finite union of linear spaces, each giving a pairwise commuting torus. The same holds after intersecting with the dephasing conditions. Every tangent vector to a smooth family through $F_N$ belongs to this union by taking limits of secants. A real vector space cannot be covered by finitely many proper subspaces, so the entire tangent space lies in one of these spaces. Thus in either problem we need only maximize the dimension of a single torus.

By Theorems~\ref{thm:refinement} and~\ref{thm:common} this amounts to counting the orbits of terminal boxes under the quarter-turn. Follow the box containing the origin. At its $j$-th simultaneous cut both indices are prescribed modulo $p^j$. We keep the central child for the next step and count the contributions of its siblings separately. There are $h$ steps, and the final central box gives one phase, frozen after dephasing.

Suppose first that $p$ is odd. At step $j$ the noncentral children form $(p^2-1)/4$ orbits of length $4$. In each orbit we work on just one child, copying the choices by rotation. Its remaining depth is $d_j=k-2j$. Each further cut has $p$ children and reduces depth by one. Thus
$$D=1+\frac{p^2-1}{4}\sum_{j=1}^h p^{k-2j}.$$
Exactly $(p-1)/2$ orbits at each step meet an axis. In each such orbit we must freeze at least one phase. We lose just one by always refining the coordinate whose residue is zero. Summing gives the $2$ odd cases.

For $p=2$ the $3$ siblings have residues $(b,b),(b,0),(0,b)$, with $b=2^{j-1}$. Write $d=k-2j$. The child $(b,b)$ is fixed by the quarter-turn. At depth $0$ or $1$ it contributes one phase. Otherwise the next simultaneous cut gives one orbit of length $4$, since neither lift of $b$ is fixed by inversion. This contributes $2^{d-2}$ phases.

The other $2$ children are interchanged by rotation. On $(b,0)$ write the indices as $b+2^jx,2^jy$. The half-turn acts by
$$\iota(x,y)=(-1-x,-y).$$
At depth zero we have one phase. At positive depth the $2^d$ terminal boxes are paired by $\iota$, except for at most $2$ fixed boxes. Indeed a fixed box cannot prescribe the parity of $x$, so must prescribe $y$ modulo $2^d$, with value $0$ or $2^{d-1}$. Cutting only in $y$ realizes both, giving $2^{d-1}+1$ phases and losing just one on dephasing.

Thus the $3$ siblings together contribute at most $2,3$ for $d=0,1$ and $3\cdot2^{d-2}+1$ for $d\ge2$. Summing over the steps and adding the central phase gives $D$. Exactly $h+1$ phases are lost in the maximizing construction, the minimum possible.
\end{proof}

For example, we obtain the following dimensions.
$$\begin{array}{c|rrrrrrrrrr}
N&2&3&4&8&9&16&25&27&32&81\\
\midrule
D&1&1&3&4&3&7&7&7&11&21\\
D_0&0&0&1&2&1&4&4&5&8&18
\end{array}$$
The program \texttt{branches.py} checks the first $8$ columns directly on the rectangles.

\subsection*{The first branching}

To intersect $2$ tori we impose both sets of equalities on the phases. Equivalently, join $2$ cells if either torus ties their phases together. There is one parameter per connected component, omitting those meeting the axes after dephasing. For odd primes the first branching occurs at the cube.

\begin{samepage}
\begin{proposition}\label{prop:cube-tori}
At $F_{p^3}$ with $p$ odd there are $2^{(p^2-1)/4}$ maximal tori before dephasing and $2^{(p-1)^2/4}$ afterwards. $2$ maximal tori differing in $l$ choices intersect in dimension $D-l(p-1)$ or $D_0-l(p-1)$, respectively.
\end{proposition}
\end{samepage}

\begin{proof}
After the first simultaneous cut the central box is constant. Each noncentral orbit has one remaining digit to prescribe. We can use either the row or the column digit, giving $p$ phases in either case. An array depending only on the row and also only on the column is constant. Thus a disagreement costs $p-1$ parameters and neither choice contains the other.

After dephasing, on an orbit meeting an axis, cutting in the coordinate of residue zero leaves $p-1$ free phases. The other cut freezes the whole orbit. Only the first choice is maximal there. This leaves $(p-1)^2/4$ independent choices off the axes.
\end{proof}

Let us draw the order $27$ case. Label the $2$ noncentral orbits by their representatives $(1,0)$ and $(1,1)$, in this order. A letter $R$ or $C$ specifies whether we use the next row or column digit on the representative. Each vertex stands for a $7$-dimensional torus. An edge joins $2$ tori with a $5$-dimensional intersection.
\begin{center}
\setlength{\unitlength}{1mm}
\begin{picture}(114,34)
\put(8,27){\makebox(14,6){\color{citeblue}$T_{RR}$}}
\put(52,27){\makebox(14,6){\color{citeblue}$T_{RC}$}}
\put(8,1){\makebox(14,6){\color{urlgreen}$T_{CR}$}}
\put(52,1){\makebox(14,6){\color{urlgreen}$T_{CC}$}}
\put(22,30){\line(1,0){30}}
\put(22,4){\line(1,0){30}}
\put(15,8){\line(0,1){18}}
\put(59,8){\line(0,1){18}}
\put(21,13){\makebox(32,8){$\mathbb T^3$}}
\put(73,24){\makebox(42,6)[l]{\color{citeblue}$2$ smaller tori}}
\put(73,18){\makebox(42,6)[l]{\color{citeblue}after dephasing}}
\put(73,10){\makebox(42,6)[l]{\color{urlgreen}$2$ maximal tori}}
\put(73,4){\makebox(42,6)[l]{\color{urlgreen}after dephasing}}
\end{picture}
\end{center}
The $2$ opposite pairs have the same intersection, the $3$-dimensional torus at the center of the square. In the first representative $(1,0)$ the zero residue is the column residue. Thus it is the column cut which leaves $2$ phases free after dephasing. The row cut freezes all $3$. After dephasing the upper tori are contained in the corresponding lower ones. The $2$ lower tori have dimension $5$ and intersect in dimension $3$.

For a cyclic group of order $p^k$ with $h=[k/2]$, the subgroup generated by $p^{k-h}$ is totally isotropic, meaning that the pairing on it is identically one. The construction in \cite{eigen} amounts here to using any rotation invariant function of the $2$ residues modulo $p^h$. For odd $p$ its dimension is $(p^{2h}+3)/4$. Thus at an even exponent it already attains the unrestricted maximum. For $k=3$ it gives $(p^2+3)/4$ against the larger value $(p^3-p+4)/4$ in Theorem~\ref{thm:dimensions}. The difference comes from allowing a different refinement on different residue boxes.

\section{Counting maximal tori}

A row cut followed by column cuts in all the children gives precisely the same boxes as the reverse procedure. To avoid counting a torus twice we count the final partitions. Maximality will always mean maximality by inclusion.

For instance, dividing a square first into $p$ horizontal strips and then subdividing each strip vertically gives the same $p^2$ small squares as making the vertical cuts first. In the counting formula the intersection of these $2$ lists must be subtracted once.

At depth $d$ the $2$ remaining indices $x,y$ belong to $\mathbb Z_{p^d}$. A tile prescribes $r$ low digits of $x$ and $s$ of $y$, with $r+s=d$. It has $p^d$ cells. Write $T_d$ for the number of partitions of this square into tiles, ignoring symmetry. Then
$$T_0=1,\qquad T_1=2,\qquad T_d=2T_{d-1}^p-T_{d-2}^{p^2}\quad(d\ge2).$$
Indeed a tile prescribing only $x$ and one prescribing only $y$ would intersect. Thus all tiles prescribe the first digit of the same coordinate, so every partition can be obtained by successive cuts. The subtracted term counts those admitting both first cuts.

For a torus with independent phases on disjoint sets of cells, inclusion in a second torus of the same form means that each free set of the first is a union of free sets of the second. In particular with free sets of equal size a free set must be preserved exactly.

\begin{samepage}
\begin{theorem}\label{odd-tiles}
For odd $p$ put $h=[k/2]$, $d_j=k-2j$ and $A_0=1$, $A_d=A_{d-1}T_{d-1}^{p-1}$ for $d\ge1$. The numbers of maximal tori at $F_{p^k}$ before and after dephasing are respectively
$$\prod_{j=1}^h T_{d_j}^{\frac{p^2-1}{4}},\qquad
\prod_{j=1}^h A_{d_j}^{\frac{p-1}{2}}T_{d_j}^{\frac{(p-1)^2}{4}}.$$
Their dimensions are respectively $D,D_0$ of Theorem~\ref{thm:dimensions}.
\end{theorem}
\end{samepage}

\begin{proof}
On one representative of each noncentral orbit the free sets are individual tiles. Before dephasing they all have the same size within this square, so all tilings are maximal and distinct.

On a square meeting the axis $y=0$, a maximal dephased choice freezes just the tile $y=0$ at full precision. Indeed the frozen tiles partition the axis into residue classes of $x$. If there is more than one, choose a class of greatest precision. All $p$ siblings occur, since a coarser class meeting their parent would contain the chosen class. The corresponding tiles have the same precision in $y$. They fill a box of depth $1$, where changing the direction of cut frees $p-1$ tiles and preserves every previous free tile. Conversely, if only the axis is frozen no enlargement is possible. The single axis tile forces a first cut in $y$, leaving the same problem on the zero child and arbitrary tilings on the others. This gives $A_d$. Multiplying over the orbits counted in Theorem~\ref{thm:dimensions} gives both formulas.
\end{proof}

\subsection*{Binary orders}

For $p=2$ the half-turn can identify different tiles within a single box. In the box with residues $(2^{j-1},0)$ its action is $\iota(x,y)=(-1-x,-y)$. Cutting in $y$ leaves the same action on the even half and the action $\jmath(x,y)=(-1-x,-1-y)$ on the odd half. Let $I_d,H_d$ count the maximal choices for $\iota$ before and after freezing $y=0$, and $J_d$ the maximal choices for $\jmath$ with no axis frozen.

\begin{samepage}
\begin{theorem}\label{binary-tiles}
At $F_{2^k}$ put $h=[k/2]$, $d_j=k-2j$ and $L=\prod_{1\le j\le h,\ d_j\ge2}T_{d_j-2}$, taking $p=2$. The numbers of maximal tori before and after dephasing are respectively
$$L\prod_{j=1}^h I_{d_j},\qquad L\prod_{j=1}^h H_{d_j}.$$
For $d\ge2$ we have
$$\begin{aligned}
J_d&=2T_{d-1}-T_{d-2}^2,\\
I_d&=I_{d-1}J_{d-1}+T_{d-1}-T_{d-2}^2,\\
H_d&=H_{d-1}J_{d-1}.
\end{aligned}$$
All $3$ sequences start with the value one at depths $0$ and $1$.
\end{theorem}
\end{samepage}

\begin{proof}
The box with residues $(2^{j-1},2^{j-1})$ has no choice at depth $0$ or $1$. Otherwise its next cut produces one orbit of length $4$, giving the factor $T_{d_j-2}$ in $L$. This leaves the paired boxes with action $\iota$. At depth $1$ a cut in $y$ for $\iota$ allows both values independently, whereas a cut in $x$ identifies them. For $\jmath$ either cut gives just one phase.

For $\jmath$ and $d\ge2$ every orbit has $2$ tiles. After a cut in $x$, inversion exchanges the $2$ halves. An arbitrary tiling of the even half gives the whole orbit partition and is recovered by restriction. The same holds for $y$. A tile prescribing only $x$ gives an orbit whose restriction to even $y$ consists of $2$ opposite parity $x$ values modulo $2^d$. They cannot be one residue class for $d\ge2$, as would be necessary for a $y$ cut. Thus the overlap consists exactly of tilings prescribing both first digits. On the even $x$ half this gives $2$ arbitrary tilings of depth $d-2$, proving the formula for $J_d$.

For $\iota$ a cut in $y$ gives independent choices on the $2$ halves, hence $I_{d-1}J_{d-1}$ maxima among these choices. None is properly contained in an $x$ choice, since each has dimension at least $2^{d-1}$ and every $x$ choice has dimension exactly $2^{d-1}$. The latter choices again correspond to arbitrary tilings on the even $x$ half. Of these, $T_{d-2}^2$ admit a $y$ cut. Every other one has a tile prescribing only $x$. Its orbit crosses both $y$ halves. To belong to a larger $y$ choice it would have to split into $2$ singleton tile orbits, one in each half. Both possible fixed tiles, $y=0$ and $y=2^{d-1}$, are in the even half. This proves maximality and the formula for $I_d$.

After dephasing, on the even $x$ half we can change cuts as in the proof of Theorem~\ref{odd-tiles} until only the axis is frozen. Reflect the result into the odd half. For $d\ge2$ this gives a tiling admitting a $y$ cut and retaining all previous free orbits. Thus we need only count the maxima among the $y$ choices. This gives $H_d$.
\end{proof}

The program \texttt{tiles.py} checks the small counts by comparing actual orbit partitions. At $p=2$ the first values are
$$\begin{array}{c|rrrrr}
d&0&1&2&3&4\\
\midrule
T_d&1&2&7&82&11047\\
I_d&1&1&2&9&123\\
J_d&1&1&3&10&115\\
H_d&1&1&1&3&30
\end{array}$$
At order $16$ the $2$ maximal tori have dimensions $7$ and $6$, according as we use $y$ or $x$ throughout the depth $2$ box with action $\iota$. Only one maximal torus remains after dephasing. At order $64$ the respective counts are $1722$ and $210$.

\subsection*{The common intersection}

Which of the nearby solutions commute with every other nearby solution? Call this set the local center. In the dephased problem we test commutation only against other dephased solutions.

\begin{samepage}
\begin{theorem}\label{thm:local-center}
At $F_{p^k}$ the local center is the common intersection of all maximal tori near the Fourier matrix. With $h=[k/2]$ its dimensions $c,c_0$ before and after dephasing are
$$\begin{array}{c|cc}
 & c & c_0 \\
\midrule
 p\text{ odd}&1+\frac{h(p^2-1)}{4}&\frac{h(2k-2h-1)(p-1)^2}{4}\\[3pt]
 p=2&1+2h+\mathbf{1}_{\{k\text{ odd},\ k\ge3\}}&h(k-h)
\end{array}$$
Both intersections are understood locally, in the respective classes of solutions.
\end{theorem}
\end{samepage}

\begin{proof}
A central solution can be adjoined to any maximal torus near the Fourier matrix. By Theorem~\ref{thm:common} the enlarged set lies in one torus, hence in the original torus by maximality. Conversely every solution lies in some maximal torus, so the common intersection is central.

In a square with no symmetry or frozen values, the partitions using only $x$ or only $y$ are both maximal. Their intersection consists of constants, leaving one phase common to all tilings. For odd $p$ this gives one phase per noncentral orbit and one at the origin. After dephasing the origin is fixed. Each orbit avoiding the axes still gives one phase. In an orbit meeting an axis, the forced cuts of Theorem~\ref{odd-tiles} follow the zero child for $d_j$ steps. At each step the other $p-1$ children are unrestricted and independent. This gives
$$c_0=\sum_{j=1}^h\left[\frac{(p-1)^2}{4}+\frac{p-1}{2}d_j(p-1)\right].$$
Here $\sum_{j=1}^h d_j=h(k-h-1)$.

For $p=2$ each child with residues $(2^{j-1},2^{j-1})$ contributes one common phase, since it is terminal or gives one unrestricted orbit. For $\jmath$ the $2$ pure cuts again force constancy. For $\iota$ before dephasing both pure cuts are maximal at depth at least $2$ by the proof of Theorem~\ref{binary-tiles}. This gives one common phase, also the answer at depth zero. At depth $1$ the unique maximal choice gives $2$ phases, accounting for the extra term. After dephasing the successive $y$ cuts leave one independent $\jmath$ square at each step and freeze the final zero child. Thus $c_0=\sum_{j=1}^h(1+d_j)=h(k-h)$. The unrestricted count includes the phase at the origin.
\end{proof}

In order $64$ the dimension of the local center increases from $7$ to $9$ on dephasing. Some maximal tori cease to be maximal when the axes are frozen, leaving fewer commutation conditions.

\subsection*{The algebra after dephasing}

For odd primes we can see directly what happens to the matrix summands. Let $A_U^0$ denote the unital algebra generated by the relative unitaries $HU^*$ when the first row and column of $H$ agree with those of $U$. In particular the identity on the fixed space belongs to the calculation, although no phase is free there.

\begin{samepage}
\begin{corollary}\label{cor:dephased}
Let $U$ be the normalized cyclic Fourier matrix at an odd prime power $p^k$. Put $h=[k/2]$, $a=(p-1)/2$, $d_j=k-2j$. Then
$$A_U^0\simeq\mathbb C\oplus\bigoplus_{j=1}^h
\left[M_{p^{d_j}}(\mathbb C)^{\oplus a^2}\oplus
\bigoplus_{e=0}^{d_j-1}M_{p^e}(\mathbb C)^{\oplus 2a^2}\right].$$
The first summand acts on a space of dimension $p^{k-2h}+4ah$ and each remaining summand has multiplicity $4$. The largest dephased torus dimension and the dimension of the dephased local center are respectively the dimensions of a maximal abelian subalgebra and the center of $A_U^0$, each diminished by one.
\end{corollary}
\end{samepage}
\begin{proof}
At step $j$ the noncentral orbits avoiding the axes number $a^2$. The full matrix summands of Theorem~\ref{thm:algebra} on those orbits survive unchanged. On the other $a$ orbits take the representative with axis $y=0$. Every dephased solution belongs to some maximal dephased torus, so the cuts following the zero child in Theorem~\ref{odd-tiles} give a common decomposition for all solutions.

At each cut there are $p-1$ children off the axis. Their depths run from $d_j-1$ down to zero. On each of them we can vary the $2$ full refinements independently of the rest, so Lemma~\ref{lem:compression} gives a full matrix algebra there. For each depth we obtain $a(p-1)=2a^2$ summands. These children and their translates exhaust the free part of the orbit.

The final zero child contributes one fixed line on each of the $4$ blocks of an orbit. Together with the final central box these lines give the stated fixed space. Every relative unitary is the identity there. The projection onto this space belongs to the algebra by subtracting all the free block projections from the identity. Thus the fixed space gives just one scalar summand. Counting the free diagonal entries, or one scalar per free summand for the center, gives the $2$ assertions.
\end{proof}

The program \texttt{algebra.py} counts the free children directly. For instance at $27$ we go from $\mathbb C\oplus M_3(\mathbb C)\oplus M_3(\mathbb C)$ to $\mathbb C^3\oplus M_3(\mathbb C)$. One of the $2$ matrix summands has been replaced by $2$ free lines and a line on which the relative unitaries are fixed. At $81$ the $2$ center dimensions for the local solutions are $5$ and $6$. In particular the increase seen in the binary example occurs also at odd order.

\section{Quadratic obstructions}

For ordinary deformations of the cyclic Fourier matrix, Nicoara and White \cite{nwsecond} proved that the $2$nd order conditions follow from the first order equations. See also the power series calculations in \cite{higher}. For limiting directions Hopkins and Nicoara \cite{obstruction} obtain cubic obstructions at orders with at least $3$ distinct prime factors, quartic ones with $2$ distinct prime factors and a repeated factor, and quintic ones for products of $2$ distinct odd primes.

For cyclic matrices the quadratic obstruction below thus comes from imposing commutation with the Fourier matrix. It applies even to sequences without a smooth parametrization.

We return to a general finite abelian group $V$ of order $N$ with a symmetric Fourier matrix $(\beta(x,y))$ as in Section 1. The normalized Fourier matrix and the operator associated to a phase array are
$$U_{xy}=\frac{\beta(x,y)}{\sqrt N},\qquad \mathcal L(E)=(U\circ E)U^*.$$
The entries of $E$ multiply the corresponding entries of $U$. A nearby solution can be written with $E=e^{i\delta A_\delta}$, where $\delta$ measures the size of the phase change. Can we tell which limiting arrays $A$ are impossible without knowing the $2$nd derivative of the deformation?

One can see the source of the obstruction already in a product of $2$ Fourier modes. Multiplying their characters pointwise adds the frequencies. Multiplying the corresponding operators $W_{u_1v_1},W_{u_2v_2}$ adds the same frequencies and introduces a factor $\beta(v_1,u_2)$, because the translation in the first operator acts on the character in the second. The equation below compares the real parts of these products.

\begin{samepage}
\begin{proposition}\label{prop:quadratic}
Suppose $U\circ E$ ranges along a sequence of normalized Hadamard matrices commuting with $U$, where
$$E=e^{i\delta A_\delta},\qquad A_\delta\ \text{real},\qquad  A_\delta\to A,\qquad \delta\to0^+ .$$
The exponential is entrywise. The Fourier coefficients $a(u,v)$ of $A$ are real, supported on $\beta(u,v)=1$ and invariant under $(u,v)\to(-v,u)$. They satisfy the quadratic equation
$$\sum_{\substack{u_1+u_2=u\\v_1+v_2=v}}  (1-\operatorname{Re}\left(\beta(v_1,u_2)\right))\,a(u_1,v_1)a(u_2,v_2)=0$$
at every frequency $(u,v)\in V^2$.
\end{proposition}
\end{samepage}
\begin{proof}
The first order statements follow from Proposition~\ref{prop:fourier}, using reality and simultaneous inversion. Put $X=\mathcal L(E)$. Since $X$ commutes with $U$ and $U^2$ is inversion,
$$X^*U=UX^*=U^2(U\circ E)^*,\qquad  \mathcal L^{-1}(X^*)(x,y)=\overline{E(y,-x)}.$$
Use $(X-I)(X-I)^*=2I-X-X^*$. Apply the real part of $\mathcal L^{-1}$ and divide by $\delta^2$. The left hand side tends to $\operatorname{Re}\left(\mathcal L^{-1}(\mathcal L(A)^2)\right)$ by self-adjointness. The right hand side tends to $(A(x,y)^2+A(y,-x)^2)/2=A(x,y)^2$. For the translation and multiplication operators $W_{uv}h(x)=\beta(x,u)h(x+v)$ we have
$$W_{u_1v_1}W_{u_2v_2}=\beta(v_1,u_2)W_{u_1+u_2,v_1+v_2}.$$
The coefficients of $A$ are real and even under simultaneous inversion. Consequently taking the real part replaces each factor $\beta(v_1,u_2)$ by its real part in the convolution. Comparing with the coefficients of $A^2$ proves the assertion.
\end{proof}

This equation has a useful consequence. Suppose that we want to prove isolation up to multiplication by a scalar. A sequence of nonscalar solutions tending to $U$ can first be multiplied by scalars so that the entry at the origin agrees with $U$. Take $\delta$ to be the norm of the small real logarithm of the phase table, and pass to a subsequence. We obtain a limiting $A$ of norm $1$ vanishing at the origin. Thus it suffices to show that every solution of the equations of orders $1$ and $2$ is constant.

\subsection*{When is the quadratic test sufficient?}

The calculation simplifies at a prime power. Here we can decide which infinitesimal directions survive without solving any equations of degree $3$ or higher. Write $T$ for the real space of arrays on $\mathbb Z_N^2$ with Fourier support in $uv=0\ (N)$. A square $A^2$ in the next statement is taken entry by entry.

For a prime power this necessary condition answers the existence question as well. In the statement $A^2$ denotes the array $(A_{ij}^2)$, so that testing membership in $T$ uses the same Fourier transform as the linearized problem.

\begin{samepage}
\begin{theorem}\label{thm:exact}
Let $N=p^k$ and let $A\in T$ be invariant under the quarter-turn. With $U$ the normalized cyclic Fourier matrix, the following are equivalent.
\begin{enumerate}
\item The Fourier coefficients of $A$ satisfy the quadratic equations of Proposition~\ref{prop:quadratic}.
\item We have $A^2\in T$.
\item The matrices $U\circ e^{itA}$, $t\in\mathbb R$, are flat unitaries commuting pairwise.
\end{enumerate}
In particular the set of limiting directions is a finite union of real linear spaces.
\end{theorem}
\end{samepage}
\begin{proof}
Take $2$ allowed frequencies $(u_1,v_1),(u_2,v_2)$, with sum $(u,v)$. The products $u_1v_1,u_2v_2$ vanish modulo $p^k$. At least one of the $2$ cross products also vanishes. Indeed the $4$ valuations, truncated at $k$, have sum at least $2k$, whereas $2$ nonzero cross products would give a sum at most $2k-2$. The remaining cross product is $uv$ modulo $p^k$.

Average the quadratic equation with the one obtained by exchanging the $2$ inputs in the sum. With $w=e^{2\pi i/N}$ we obtain exactly
$$\frac{1-\operatorname{Re}\left(w^{uv}\right)}{2}\,\widehat{A^2}(u,v)=0.$$
The prefactor vanishes precisely on the allowed set. This proves the equivalence of the first $2$ conditions.

On any of the test rectangles of Lemma~\ref{lem:rect} write $A_{ij}=a_i+b_j$. For $A^2$ the mixed difference on $2$ rows and $2$ columns is
$$2(a_i-a_l)(b_j-b_m).$$
If this vanishes identically, one of the $2$ functions is constant. Thus $A$ belongs to one of the linear spaces in Theorem~\ref{thm:rectangle}, giving the third condition. The implication back to the first follows by taking $A_t=A$ in the limiting calculation. The description by finitely many choices of rectangles proves the last assertion.
\end{proof}

For example, at $F_9$ the first order space has dimension $6$. On each row residue class and each column residue class the square test eliminates the possibility of simultaneous variation in both indices. By rotation the phase depends only on the $2$ residues modulo $3$. This leaves the $3$ dimensions found directly at the prime square.

The same argument explains a difficulty with several primes. The $2$ cross products can now be nonzero at different primes. At order $6$ the allowed frequencies $(2,3)$ and $(3,2)$ have cross products $4$ and $9$, both nonzero modulo $6$. For the same output $(5,5)$ we can also use $(5,0)$ and $(0,5)$. The sum of the $2$ ordered weights is $7/2$ for the first decomposition and $1/2$ for the second. Thus the weight in the quadratic sum can depend on the decomposition of the output. The program \texttt{algebra.py} checks the cross product argument by enumerating the pairs of allowed inputs at small prime powers.

\subsection*{Changes of row and column phases}

Let us apply the quadratic condition first to velocities which disappear in ordinary dephasing. These form a space of dimension $2N-1$ before imposing commutation, with the only redundancy coming from adding a constant to the row function and subtracting it from the column function.

\begin{samepage}
\begin{proposition}\label{prop:axes}
A velocity made up of row and column functions can occur as a limiting direction in Proposition~\ref{prop:quadratic} exactly when it has the form $A(x,y)=g(x)+g(y)$ with $g$ real and even and with Fourier support contained in a totally isotropic subgroup of $V$.
\end{proposition}
\end{samepage}

\begin{proof}
For a velocity made solely of row and column functions, rotation and inversion give $A(x,y)=g(x)+g(y)$ with $g$ real and even. For nonzero $u,v$ the test gives
$$(1-\operatorname{Re}\left(\beta(u,v)\right))\widehat g(u)\widehat g(v)=0.$$
The subgroup generated by the Fourier support of $g$ must therefore be totally isotropic, meaning that $\beta$ is identically one on the square of this subgroup. Conversely such a $g$ integrates by taking $E=e^{i\delta A}$. These are row and column changes. All Fourier coefficients remain on the square of the subgroup, where rotation has no phase factor and the $W_{uv}$ commute. This proves pairwise commutation.
\end{proof}

For the usual cyclic group of order $N$, write $N=m^2h$ with $h$ squarefree. The condition $N\,\big|\,u^2$ is equivalent to $N/m\,\big|\,u$. These frequencies form a totally isotropic subgroup of order $m$. The allowable $g$ are therefore precisely the even functions of $x\bmod m$, of real dimension $[m/2]+1$.

For example, in the cyclic case a frequency $u$ is isotropic when $w^{u^2}=1$, that is, $u^2=0\ (N)$. When $N$ is squarefree every prime divisor of $N$ must then divide $u$, so $u=0$ in $\mathbb Z_N$. This leaves only the scalar direction among these velocities. A deformation involving genuinely mixed coefficients still has to be ruled out.

\subsection*{2 Fourier matrices of order 9}

The dephased circle at $F_9$ multiplies the entries with both indices prime to $3$ by the same phase. The $2$ Fourier matrices $F_9$ and $F_3\otimes F_3$ lie in different permutation classes \cite{tad}. On the group $V=\mathbb Z_3^2$ the same order gives a different answer. For the standard pairing put $\beta(u,v)=w^{\langle u,v\rangle}$ with $w=e^{2\pi i/3}$ and the usual dot product modulo $3$.

\begin{samepage}
\begin{theorem}
For the standard dot product on $\mathbb Z_3^2$, every complex Hadamard matrix close to $F_3\otimes F_3$ and commuting with it is a scalar multiple.
\end{theorem}
\end{samepage}

\begin{proof}
Normalize a putative sequence as above and let $a(u,v)$ be the Fourier coefficients of its limiting array. There is no nonzero isotropic vector, since a nonzero square in $\mathbb Z_3$ is one. By Proposition~\ref{prop:axes} we need only eliminate the mixed coefficients.

Let $J(s,t)=(-t,s)$. Mixed pairs on the allowed support are $(u,\eta Ju)$, $\eta=\pm1$. For fixed $\eta$ the rotation has $2$ orbits, with coefficients $x,y$ according as $u$ has $1$ or $2$ nonzero coordinates. At $(u,\eta Ju)$ the only contributions with nonzero weight come from independent $u_1,u_2$ with $v_j=\eta Ju_j$. Indeed, an axis summand forces $\langle v_1,u_2\rangle=0$ by orthogonality of the other summand and of the sum. For mixed summands nonzero weight requires independence. The equation for their sum then forces the $2$ signs to agree.

All nonzero weights equal $3/2$. For $u=(1,0)$ the $6$ ordered decompositions have $u_1=(s,\pm1)$ for $s=0,1,2$ and $u_2=u-u_1$. $2$ give $y^2$ and $4$ give $xy$. For $u=(1,1)$ the $2$ same-type terms give $x^2$ and $4$ give $xy$. Hence
$$y(y+2x)=0,\qquad x(x+2y)=0 .$$
If neither vanishes, substitution gives $x=4x$, impossible for real $x\ne0$. Thus both coefficients vanish for each sign.
\end{proof}

The $6$ terms for every output of this form are checked by \texttt{quadratic.py}. To put the result in perspective, let $G=\mathbb Z_3$ and $w=e^{2\pi i/3}$. In $F_3\otimes_Q F_3$ take the old column $(-b,j)$ as the new column $(j,b)$. For symmetric $Q$ this gives the family
$$(K_Q)_{ia,jb}=w^{aj-ib}Q_{ij},\qquad Q_{ij}=Q_{ji}.$$
For a dephased table there are $3$ arbitrary phases. The matrices commute pairwise by \cite{comm1}. Thus an equivalence of Hadamard matrices has taken an isolated point modulo scalars to a point on a $3$-dimensional dephased commuting torus.

\begin{samepage}
\begin{question}
For a fixed elementary abelian group, how does the local dimension of the set of Hadamard matrices commuting with a symmetric Fourier matrix depend on the choice of that Fourier matrix?
\end{question}
\end{samepage}

For example, take $w=e^{2\pi i/3}$ and replace $w^{x_1y_1+x_2y_2}$ on $\mathbb Z_3^2$ by $w^{x_1y_2+x_2y_1}$. This interchanges the coordinates of the column index. With the new ordering the submatrix with $x_2=y_2=0$ consists entirely of ones. Thus the first coordinate line is isotropic. The construction with that line gives a dephased circle, in contrast with the dot product. For larger odd primes an anisotropic plane has many more possible nonzero multiples relating a vector to its orthogonal complement. One can ask whether isolation still holds on such planes.

\section{Squarefree orders}

For the cyclic group write $U_{xy}=w^{xy}/\sqrt N$ with $w=e^{2\pi i/N}$. A square divisor $m^2>1$ gives the symmetric deformation
$$H_{xy}=U_{xy}e^{it(g(x)+g(y))}$$
for any nonconstant even real function $g$ of the residue modulo $m$, by Proposition~\ref{prop:axes}. We can thus restrict attention to squarefree orders.

Write each index as its list of residues modulo the prime factors of $N$. By the Chinese remainder theorem the Fourier matrix becomes a tensor product of cyclic Fourier matrices, possibly with a different primitive root at each prime. A frequency $(u,v)$ is allowed when $\beta(u,v)=1$. This means that at each prime at most one of $u,v$ is nonzero, since the nontrivial local roots have distinct prime orders. The support of a frequency is the set of primes where one of its entries is nonzero. We consider real coefficients $a(u,v)$ on the allowed frequencies, invariant under the quarter-turn and satisfying Proposition~\ref{prop:quadratic}.

For example, at $N=6$ we may take $u=2$, $v=3$, since $uv=0\ (6)$. Modulo $2$ only $v$ is nonzero and modulo $3$ only $u$ is nonzero. On the other hand $(1,1)$ is forbidden at both primes. Such forbidden frequencies are useful as outputs of the quadratic equation, since they restrict the possible pairs of inputs.

The important outputs in the quadratic equation have both entries nonzero at certain primes. At each of these primes one input must supply the entire first entry, the other the entire second entry. If the primes form a maximal support then neither input can involve any other prime. Under transposition this simple observation makes all the terms have the same sign.

\subsection*{A reflection test at every squarefree order}

For $\tau^2=1$ modulo $N$ put $R_\tau(u,v)=(\tau v,\tau u)$. This exchanges the $2$ coordinates and independently reverses signs at a chosen set of primes.

\begin{samepage}
\begin{proposition}\label{reflected}
Suppose $N$ is squarefree. Take any nonempty inclusion-maximal support $S$ of a nonzero coefficient in a real solution of the quadratic condition of Proposition~\ref{prop:quadratic}. For each $\tau$ as above, the products
$$a(u,v)a(R_\tau(u,v))$$
on $S$ either have both signs or all vanish. In particular there is no nonscalar direction which is an eigenvector of even one such reflection on its maximal supports. The Fourier matrix is locally isolated modulo scalars in the commuting Hadamard problem under the additional symmetry $C_{xy}=C_{\tau y,\tau x}$, in particular under symmetry by transposition.
\end{proposition}
\end{samepage}
\begin{proof}
For a mode on $S$ put $x=u+\tau v$. At every prime of $S$ just one of $u,v$ is nonzero, so $x$ has support $S$. Consider the output $(x,\tau x)$. Both summands must use every prime of $S$, hence use exactly $S$ by maximality. At each prime their placements are complementary. The mate of any contributing mode $(i,j)$ must therefore be $(\tau j,\tau i)$. Adding the $2$ ordered weights gives
$$w(i,j)=2-\operatorname{Re}\left(\beta(j,\tau j)\right)-\operatorname{Re}\left(\beta(i,\tau i)\right)>0.$$
Indeed a nonempty coordinate support yields a nontrivial product of roots of distinct prime orders. The weight is constant on the $2$-element orbit. Thus, even within each fibre $i+\tau j=x$, the nonzero products cannot all have the same sign. Equivalently the sums of $w(i,j)$ times the squares of the reflection-even and reflection-odd parts on the fibre are equal, by subtracting the squares. This gives the eigenvector exclusion.

The entry symmetry preserves the Fourier matrix itself since $\tau^2=1$. Dividing entrywise by the Fourier matrix, fixing the scalar at the origin and taking the limiting real logarithm preserves the symmetry. The corresponding permutation of Fourier coefficients is $R_\tau$ since this transformation is self-adjoint for the cyclic pairing. The preceding exclusion therefore gives local isolation.
\end{proof}

For an independent count of these decompositions, \texttt{reflections.cu} tests all ordered pairs of nonzero allowed modes at orders $30,105,210,1155,2310$. It selects equal supports $S$ with both output coordinates supported exactly on $S$ and their squares equal. At each active prime there are $2$ choices of axis, $p-1$ nonzero values, and $2$ signs except at $2$, where there is one. Thus each support contributes
$$\prod_{p\in S}2(p-1)(1+\mathbf{1}_{\{p>2\}})$$
ordered pairs, counting the signs only on the support. The check in \texttt{reflections.py} sums this formula by support size. The counts do not decide the simultaneous cancellation equations.

For $\tau=1$ the symmetry is ordinary transposition. Thus for symmetric matrices, isolation modulo scalars is equivalent to squarefreeness, with no restriction on the number of primes. Without symmetry the terms can have opposite signs. Let us see what happens in the first case where they can cancel.

\subsection*{Products of 2 distinct primes}

\begin{samepage}
\begin{theorem}\label{thm:pq}
Let $p,q$ be distinct primes. The usual $F_{pq}$ is isolated modulo scalars among the complex Hadamard matrices commuting with it.
\end{theorem}
\end{samepage}

\begin{proof}
Otherwise multiply each nearby solution by a scalar to fix the entry at $(0,0)$ and take a sequence of nonscalar solutions tending to $F_{pq}$. Use the norm of the small real logarithm as $\delta$ in Proposition~\ref{prop:quadratic}. After taking a subsequence we obtain a limiting array $A$ of norm $1$ with $A(0,0)=0$.

Write the cyclic Fourier matrix on $V=\mathbb Z_p\times\mathbb Z_q$ using the Chinese remainder theorem. Its entries are $\beta(x,y)=w_p^{x_1y_1}w_q^{x_2y_2}$ with $w_p,w_q$ primitive roots of orders $p,q$. Thus $\beta(x,y)=1$ precisely when each of the $2$ coordinate products vanishes in its field. All the mixed frequencies have one index supported on the first factor and the other on the second.

Fix $u\ne0$ in $\mathbb Z_p$ and $v\ne0$ in $\mathbb Z_q$. For the Fourier coefficients put
$$A_\pm=a((u,\pm v),0),\qquad B_\pm=a((u,0),(0,\pm v)).$$
Write $e^{iP}$ and $e^{iQ}$ for the self-pairings of $(u,0)$ and $(0,v)$, respectively. Their orders are exactly $p,q$. Define
$$\alpha_\pm=1-\cos(P\pm Q),\qquad b=2-\cos P-\cos Q.$$
All $3$ numbers are positive.

Take the output frequency $((u,sv),(u,tv))$ with $s,t=\pm1$ in the quadratic equation. In each factor the $2$ nonzero output coordinates must have come from different summands. Up to exchange of the summands there are just $2$ choices. We can use the $2$ axes, with coefficients $A_s,A_t$, or the frequencies
$$((u,0),(0,tv)),\qquad ((0,sv),(u,0)),$$
with coefficients $B_t,B_{-s}$ by rotation. The total weights in the $2$ orders are $1-\cos(P+stQ)$ and $b$, respectively. Taking equal and opposite signs in turn gives
$$\alpha_+ A_\pm^2+b B_+B_-=0,\qquad \alpha_- A_+A_-+b B_\pm^2=0.$$
When one prime is $2$ we have $B_+=B_-$ by inversion or equality, so the first equations force all $4$ real numbers to vanish. At $2$ odd primes, a nonzero solution would have $|A_+|=|A_-|>0$ and $|B_+|=|B_-|>0$. Taking absolute values in both equations would then give $\alpha_+=\alpha_-$. This contradicts $\sin P\sin Q\ne0$.

This eliminates every mixed frequency. Proposition~\ref{prop:axes} forces $A$ to be constant, which contradicts the normalization.
\end{proof}

For $F_6$ there is just one orbit of mixed frequencies. Here is the full calculation in miniature. Take the nonzero frequency modulo $2$ and either nonzero frequency modulo $3$. We have
$$\cos P=-1,\qquad \cos Q=-\frac12,\qquad
\alpha_+=\alpha_-=\frac12,\qquad b=\frac72.$$
The $2$ signs in each of $A_\pm,B_\pm$ give identical coefficients by simultaneous inversion, since the nonzero coordinate modulo $2$ is its own negative. Denote the common values by $A,B$. The equation at the equal-sign output reads
$$A^2+7B^2=0.$$
Thus the single mixed orbit disappears together with the axis orbit having both primes in its support. The remaining axis frequencies are eliminated by the row and column test. Of the original $5$ parameters only the scalar survives.
 For comparison, without the commutation requirement Karlsson \cite{kar} constructed a $3$-parameter family of Hadamard matrices of order $6$. This example already shows why one must keep the quadratic condition even in the absence of isotropic frequencies. The file \texttt{quadratic.py} checks the decompositions across a range of pairs of primes.

\section{Orders with 3 prime factors}

Consider $F_{30}$ and $F_{105}$. At both orders the linearized equations allow a frequency to use all $3$ primes, with a choice of $2$ axes at each prime. To test such a coefficient we ask for an output with both coordinates nonzero at every prime in its support. The $2$ inputs must then occupy complementary axes there. If we start with a maximal support we have isolated a small system of quadratic equations.

At order $105$ we can vary the sign of the frequency independently at each prime. At order $30$ this fails at $2$. We will keep track of the $2$ axes at this factor separately. In both calculations we use the elementary fact that reduction modulo a prime above $2$ preserves the order of every root of unity of odd order. Indeed a nontrivial root of odd order $m$ cannot reduce to one, since the sum of its first $m$ powers vanishes. Apply this also to its powers.

\subsection*{The factor 2}

Let $N=2M$ with $M$ odd and squarefree. Consider a real solution of the quadratic equations in Proposition~\ref{prop:quadratic} on the allowed support, invariant under the quarter-turn. At each frequency of the odd factors group its coefficients into a vector $z=(z_0,z_1,z_2)$ according to the $3$ possibilities at $2$,
$$(0,0),\qquad (1,0),\qquad (0,1).$$
The quarter-turn interchanges the last $2$ positions. Write $B_1,B_2$ for the functions on $\mathbb Z_M^2$ whose Fourier coefficients are $z_1,z_2$ respectively. Both are real by invariance under inversion.

In terms of functions of the original indices, the last $2$ components multiply the alternating signs $(-1)^i$ and $(-1)^j$, respectively. Their product has sign $(-1)^{i+j}$, a frequency absent from the linearized problem. Reading the quadratic equation at this frequency gives the following orthogonality condition.

\begin{samepage}
\begin{lemma}\label{lem:nonoverlap}
Let $P$ be the Fourier projection onto frequencies $(u,v)$ such that $u,v$ have disjoint supports among the odd primes. Then $P(B_1B_2)=0$.
\end{lemma}
\end{samepage}
\begin{proof}
Use the output $(1,1)$ at $2$ and any frequency retained by $P$ elsewhere. At each odd factor, inputs on different axes with nonzero entries would give $2$ nonzero output entries. Thus all odd pairings in the weights are trivial. At $2$ we need one input on each axis. The ordered weights are zero and $2$, so the equation says precisely that the corresponding coefficient of $B_1B_2$ vanishes.
\end{proof}

\begin{samepage}
\begin{theorem}\label{even-triple}
If every frequency with nonzero coefficient uses at most $2$ odd primes, the solution is scalar. In particular $F_{2pq}$ is locally isolated up to scalars in its Hadamard commutant for distinct odd primes $p,q$.
\end{theorem}
\end{samepage}
\begin{proof}
Fix $2$ odd primes $p,q$ and nonzero frequencies $u,v$ there, with self-pairings $e^{iP},e^{iQ}$. We first show that the coefficients using these primes are odd at each of them. We can work entirely at $2pq$ for this step, since overlap at $p,q$ forces both inputs to use both primes.

\smallskip
\noindent\textit{The $4$ outputs at $2$.} For $s=\pm1$ write $A_s,B_s'$ for the vectors of coefficients with odd placements
$$((u,sv),0),\qquad ((u,0),(0,sv)),$$
respectively. These determine all the placements and signs by rotation and inversion. Put
$$\alpha_\pm=1-\cos(P\pm Q),\qquad b=2-\cos P-\cos Q,\qquad D=\cos P-\cos Q.$$
Here $0<\alpha_\pm<2$, $b>0$, $|D|<2$ and $\alpha_+\ne\alpha_-$. At the odd output $((u,sv),(u,tv))$ the inputs, after rotating the second, give the $2$ pairs $(A_s,A_t)$ and $(B_t',B_{-s}')$. For vectors $r,s$ define
$$\begin{aligned}
 F(r,s)&=r_0s_0+r_1s_2+r_2s_1,&G(r,s)&=r_1s_0+r_0s_2,\\
 H_\pm(r,s)&=(2-\alpha_\pm)r_1s_1+(2+\alpha_\pm)r_2s_2,&K(r,s)&=(2+D)r_1s_1+(2-D)r_2s_2.
\end{aligned}$$
The outputs $(0,0),(1,0),(0,1)$ at $2$ give respectively
$$\alpha_{st}J(A_s,A_t)+bJ(B_t',B_{-s}')=0,\qquad J=F,G,G^t.$$
Indeed equal binary inputs give the crossed terms in $F$ after the rotation, and a single nonzero input gives $G$ or its transpose. For $(1,1)$ the binary pairing changes the sign of one of the $2$ ordered characters, giving
$$H_{st}(A_s,A_t)+K(B_t',B_{-s}')=0.$$
For instance the weights for the first pair are $1+\cos(P+stQ)$ and $3-\cos(P+stQ)$. The program \texttt{cube.py} checks all $8$ combinations of placements and outputs.

\smallskip
\noindent\textit{Separating the signs.} Write $A_s=x+sy$, $B_s'=w+sz$. Here $x,w$ are the averages over the $2$ signs and $y,z$ are the corresponding differences divided by $2$. Our goal is $x=w=0$. It is helpful to separate the argument into $2$ questions. Can the average and difference both be present in a given placement? If they can, are the resulting angle identities possible for roots of unity of distinct prime orders?

 Subtract the equations with signs $(s,t)$ and $(-s,-t)$, using both the symmetric and the alternating parts of $G$. This gives
$$\begin{aligned}
 F(x,y)=G(x,y)=G(y,x)=H_+(x,y)&=0,\\
 F(w,z)=G(w,z)=G(z,w)=K(w,z)&=0.
\end{aligned}$$
For diagonal values abbreviate $F(r,r)=F(r)$, and similarly for the other forms. Put $J(r)=(F(r),G(r))$, $S=\alpha_++\alpha_-$ and $T=\alpha_+-\alpha_-$. Averaging over the simultaneous sign change, then adding and subtracting the first $2$ vector equations, gives
$$\begin{aligned}
 2bJ(w)&=-SJ(x)-TJ(y),& 2bJ(z)&=TJ(x)+SJ(y),\\
 K(z)-K(w)&=H_+(x)+H_+(y),& K(z)+K(w)&=H_-(y)-H_-(x).
\end{aligned}$$
In a nonzero solution both $y,z$ have nonzero last pairs. Otherwise positivity in the last line kills all last pairs and the scalar calculation in the proof of Theorem~\ref{thm:pq} applies.

For a pair of nonzero vectors $r,s$ as in either line of the mixed equations, write the last form as $h r_1s_1+k r_2s_2$ with $h,k>0$. The equations in $s$ have rows
$$(r_0,r_2,r_1),\quad (r_1,0,r_0),\quad (r_2,r_0,0),\quad (0,hr_1,kr_2).$$
The minors formed by rows $1,2,3$ and $2,3,4$ give $r_0(r_0^2-r_1^2-r_2^2)=0$ and $r_0r_1r_2=0$ by taking determinants. If $r_0\ne0$, substitution gives, up to scaling and interchange, $(1,\varepsilon,0),(1,0,-\varepsilon)$ with $\varepsilon=\pm1$. Thus $J(r),J(s)$ span the $2$ lines of slopes $1,-1$. If $r_0=0$ then $s_0=0$ and
$$\frac{r_2}{r_1}=-\frac{s_2}{s_1}=\pm\sqrt{\frac hk},\qquad G(r)=0,\qquad |F(r)|=\frac{h r_1^2+k r_2^2}{\sqrt{hk}}.$$
In particular $F(r),F(s)$ have opposite signs.

The pairs $J(x),J(y)$ and $J(w),J(z)$ have the same span since $S^2-T^2>0$. If it were $2$-dimensional, both pairs would give the $2$ lines of slopes $1,-1$. But $2bJ(w)=-SJ(x)-TJ(y)$ lies on neither line since $ST\ne0$. Thus only the case of vanishing initial coordinates can occur for a pair of nonzero vectors.

\smallskip
\noindent\textit{Eliminating the even parts.} The $3$ possibilities with $x$ or $w$ nonzero give scalar identities involving only the angles. We derive them before reducing modulo $2$.

If $x\ne0$ and $w=0$, put $R=(2-\alpha_+)/(2+\alpha_+)$. Then $x_2^2=Rx_1^2$, $y_2^2=Ry_1^2$. The equations for $J(w)$ and $K(w)$ give
$$Sx_1^2=Ty_1^2,\qquad (4-S+(4+S)R)x_1^2=T(1-R)y_1^2.$$
Eliminating the squares gives $S\alpha_+=4$.

If $x=0$ and $w\ne0$, the opposite signs of $F(w),F(z)$ give $T>0$ and $K(w)/K(z)=T/S$. Setting $Y=y_1^2$, $Z=y_2^2$ gives
$$2K(w)=T(Y-Z),\qquad 2K(z)=(4-S)Y+(4+S)Z.$$
Thus $Y>Z$ and $(S-2)Y=(S+2)Z$. Since $G(y)=0$ we have $y_0=0$. Now $2b|F(w)|=T|F(y)|$ gives $2\sqrt{YZ}=b(Y-Z)/\sqrt{4-D^2}$, whence
$$(S^2-4)(4-D^2)=4b^2$$
after eliminating $Y,Z$.

If $x,w$ are both nonzero, $H_-/H_+$ has the same value $L=(4-\alpha_+\alpha_-)/(4-\alpha_+^2)$ on $x,y$. Put $h=|H_+(x)-H_+(y)|$. We have $K(w)+K(z)=Lh>0$. Taking absolute values in $\alpha_+(F(x)+F(y))=b(F(z)-F(w))$ gives
$$\frac{\alpha_+ h}{\sqrt{4-\alpha_+^2}}=\frac{bLh}{\sqrt{4-D^2}},\qquad
\alpha_+^2(4-\alpha_+^2)(4-D^2)=b^2(4-\alpha_+\alpha_-)^2,$$
where the second equality follows by canceling $h$ and substituting for $L$.

Reduce the algebraic integers $2\alpha_+,2\alpha_-,2b,2D$ modulo a prime above $2$, writing their images as $a,c,d,d$ respectively. All are nonzero and $a\ne c$. Indeed, for the images $\xi,\eta$ of $e^{iP},e^{iQ}$ put $f(t)=t+t^{-1}$. Then
$$a=f(\xi\eta),\qquad c=f(\xi\eta^{-1}),\qquad d=f(\xi)+f(\eta).$$
Equal values of $f$ require equal or inverse arguments, and the $2$ roots have distinct odd prime orders. Multiplying the $3$ proposed identities by $4,16,64$ respectively and reducing gives
$$a(a+c)=0,\qquad (a+c)^2d^2=0,\qquad a^4d^2=d^2a^2c^2,$$
all impossible. This proves $x=w=0$. Only the weights have been reduced. The unknown coefficients were eliminated over the reals.

\smallskip
\noindent\textit{Returning to the physical variables.} The equations now give
$$F(y)=G(y)=F(z)=G(z)=0,\qquad H_+(y)=H_-(y)=K(z).$$
Thus $y_1^2=y_2^2$ and $y_1y_2,z_1z_2\le0$. In a nonzero solution $y_1y_2<0$. These product signs are unchanged by rotating the placements. Oddness in $v$ and simultaneous inversion give oddness in $u$ as well.

We next eliminate the last $2$ positions on single odd supports. Fix $u\ne0$ at $p$ and take output $(u,u)$ there, $(1,1)$ at $2$ and zero elsewhere. Write $R$ for the vector attached to the single first-axis frequency $u$ and put
$$H(r,s)=(1+\cos P)r_1s_1+(3-\cos P)r_2s_2.$$
The contribution from $p$ alone is $H(R,R)$. Any additional odd prime $q$ must occur in both inputs on the same axis, with opposite frequencies. Writing $A(v),B(v)$ for $A_+,B_+'$ at $u,v$, the $2$ choices of axis contribute
$$H(A(v),B(v))+H(B(v),A(-v))=0.$$
Indeed the pairing at $q$ is trivial and the second input is rotated as before. Hence $H(R,R)=0$, so $R_1=R_2=0$.

Finally group the terms of $B_1,B_2$ by their odd supports and placements. Apart from constants, each group is odd in both of its active variables. On a product of $2$ groups the projection of Lemma~\ref{lem:nonoverlap} acts as zero if they use different axes at a common prime and as the identity otherwise. Evaluating at the physical origin shows that the product of the constant coefficients is zero. Taking the mean instead gives by Parseval a sum of the products $z_1z_2$ over all odd frequencies. Each is nonpositive, with a strictly negative term for every nonzero system on a pair of odd primes. Thus all such systems vanish. The remaining frequencies lie on the axes, so Proposition~\ref{prop:axes} finishes the proof.
\end{proof}

\subsection*{3 odd factors}

For comparison with the binary coordinate, on an odd cyclic factor the characters with frequencies $u$ and $-u$ are distinct as soon as $u\ne0$. Taking their sum and difference separates the even part from the odd part. With $3$ factors these sign changes can be made independently.

Consider an overlap on $3$ odd primes. At each prime we have $2$ choices of axis for the first input. Interchanging the $2$ inputs leaves $4$ choices. We can label them by the vertices of a square, fixing the placement at the first prime and recording the choices at the other $2$. The signs of the $2$ remaining frequencies give a second square.

The point of reducing modulo $2$ is that a sum over the sign square cancels every product of $2$ different entries with its translate. The $4$ remaining values then have sum zero. Over a field of characteristic $2$ this says precisely that the values at the $4$ vertices come from an affine function. We describe the reduction for an arbitrary number of primes, to make clear where this argument stops.

At odd order we can reduce the entire system modulo $2$. For instance, at $105=3\cdot5\cdot7$, fix nonzero frequencies at the $3$ primes, up to sign. By rotation we can prescribe both the axis and the sign at $3$. The $2$ other primes leave $4$ placements, and for each placement $4$ choices of signs. Thus we have $4$ functions on a square. The point of reducing modulo $2$ is that these functions become affine.

\begin{samepage}
\begin{lemma}\label{binary-cube}
At odd squarefree order consider a nonempty inclusion-maximal support of a real quarter-turn invariant solution of Proposition~\ref{prop:quadratic} on the allowed frequencies. Number its primes $p_0,\ldots,p_l$ and put $E=\mathbb F_2^l$. Then over the algebraic closure of $\mathbb F_2$ there are roots $z_j$ of orders $p_j$ and functions $a_b:E\to\overline{\mathbb F}_2$ for $b\in E$, not all zero, satisfying
$$\sum_{d\in E} k_d a_{r+d}(x+rd)a_{r+d}(x+rd+d)=0\qquad(r,x\in E),$$
where products of indices are coordinatewise and
$$w_d=z_0\prod_{j=1}^l z_j^{(-1)^{d_j}},\qquad k_d=w_d+w_d^{-1}.$$
The $k_d$ are nonzero and distinct, with $\sum_d k_d=\prod_{j=0}^l(z_j+z_j^{-1})\ne0$.
\end{lemma}
\end{samepage}

\begin{proof}
Start with a nonzero coefficient on this support. Fix the nonzero frequencies $u_j$ it uses and rotate to place $u_0$ in the first entry. Write $a_b(x)$ initially for the real coefficient using $(-1)^{x_j}u_j$ in the first or second entry according as $b_j=0$ or $1$, for $j>0$.

Use outputs with entries $(u_0,u_0)$ at the first prime and signs $y,y+r$ on the $2$ copies of the other frequencies. By maximality both inputs have exactly the chosen support. If the input supplying the first $u_0$ has placement $b$, its signs are $y+rb$. Rotating the other input to the same placement gives signs $y+rb+r+b$. Thus their difference is $d=r+b$. Taking $y=x+r$ gives the $2$ arguments in the statement.

Put $\zeta_j=\beta_j(u_j,u_j)$ for the local pairings and $r_0=b_0=0$. Let $A,B$ be the products of $\zeta_j^{(-1)^{r_j}}$ over $b_j=0,1$ respectively. Twice the sum of the ordered weights is $4-A-A^{-1}-B-B^{-1}$. These homogeneous equations have algebraic coefficients. Normalizing one unknown to one, the weak Nullstellensatz gives a solution in a number field. At a prime above $2$ divide by a coordinate of least valuation, then reduce. At least one coordinate survives.

Take $z_j$ to be the square root of the reduced $\zeta_j$. It still has order $p_j$. Since $\sqrt{A/B}=w_d$, the reduced weight is
$$A+A^{-1}+B+B^{-1}=\left(\sqrt{AB}+\frac1{\sqrt{AB}}\right)k_d.$$
The first factor depends only on $r$ and is nonzero by the distinct prime orders. Cancelling proves the formula. The same orders preclude $w_d=1$ and $w_d=w_e^{\pm1}$ for $d\ne e$. The sum follows by expansion.
\end{proof}

\begin{samepage}
\begin{theorem}\label{odd-triple}
For $l\le2$ the equations of Lemma~\ref{binary-cube} have only the zero solution, even for roots of pairwise coprime odd orders greater than $1$. In particular every nonconstant solution of the original quadratic equations at odd squarefree order uses at least $4$ primes on each maximal support.
\end{theorem}
\end{samepage}

\begin{proof}
Sum over $x$. For $d\ne0$ the terms indexed by $x$ and $x+d$ cancel in characteristic $2$. Hence $\sum_x a_r(x)=0$ for every $r$. This suffices for $l=0$. For $l=1$ the functions are constant and their squares have zero convolution with $k$. On an elementary abelian $2$-group in characteristic $2$ any convolution operator squares to the scalar given by the square of the sum of its coefficients. Thus $k$ acts invertibly and the constants vanish.

For $l=2$ the zero sum removes the coefficient of $x_1x_2$, leaving
$$a_r(x)=c_r+L_r x_1+M_r x_2.$$
We show that the $2$ slopes vanish. Put $Z_r=L_rM_r$, let $T_1,T_2$ translate the index $r$ in the $2$ directions and denote the weights in the order $00,10,01,11$ by $a,b,c,d$. The coefficients of $x_1,x_2$ give
$$\begin{aligned}
(a+cT_2)L^2&=(cT_2+dT_1T_2) Z,\\
(a+bT_1)M^2&=(bT_1+dT_1T_2) Z.
\end{aligned}$$
Indeed at displacement $e$ the first coefficient is $(1+e_1)L_{r+e}^2+e_2 Z_{r+e}$, independently of the common shift in the arguments. The second follows by symmetry. All squares of functions are pointwise.

Squaring either left operator gives a nonzero scalar. Thus $L^2=PZ$ and $M^2=QZ$ with convolution kernels
$$P=\frac{(c^2,cd,ac,ad)}{(a+c)^2},\qquad Q=\frac{(b^2,ab,bd,ad)}{(a+b)^2}.$$
It remains to solve one equation on the square, namely $Z^2=(PZ)(QZ)$. Put $S=a+b+c+d$. Summing over $r$ kills the cross terms because $\sum_r Z_{r+i}Z_{r+j}=0$ for $i\ne j$. The coefficient of $(\sum_r Z_r)^2$ is
$$1+\sum_i P_iQ_i=\frac{a^2S^2}{(a+c)^2(a+b)^2}\ne0.$$
Thus $Z$ is affine too.

Write $p'=\sum_iP_i=(c+d)/(a+c)$ and $q'=\sum_iQ_i=(b+d)/(a+b)$. Since every translate of $Z$ differs from it by a constant, $PZ$ and $QZ$ differ from $p'Z$ and $q'Z$ by constants. The $4$ values of $Z$ therefore satisfy one quadratic with leading coefficient
$$1+p'q'=\frac{(a+d)S}{(a+c)(a+b)}\ne0.$$
A constant solution must be zero. Otherwise $Z$ takes just $2$ values and $Z_r=z+t\lambda(r)$ for some $t\ne0$ and a nonzero binary linear form $\lambda$. Subtracting the equations for these $2$ values and dividing by $t^2$ gives
$$1+p'q'+p'\sum_i Q_i\lambda(i)+q'\sum_i P_i\lambda(i)=0.$$
Put $B=ab+cd$, $C=ac+bd$ and $D=ad+bc$. After multiplication by $(a+c)^2(a+b)^2$ the left sides for $\lambda(r)=r_1,r_2,r_1+r_2$ are respectively
$$a^2S^2+BD,\qquad a^2S^2+CD,\qquad a^2S^2+BC.$$
For $s_j=z_j+z_j^{-1}$ direct expansion gives
$$B=s_0^2s_2^2,\qquad C=s_0^2s_1^2,\qquad D=s_1^2s_2^2,\qquad S=s_0s_1s_2.$$
The program \texttt{cube.py} checks these identities by formal polynomial arithmetic. Thus vanishing would require $a=s_j$ for some $j$, giving $z_0z_1z_2=z_j^{\pm1}$, impossible by coprimality. Hence $Z=0$, so $L=M=0$ and the constant functions vanish as before.
\end{proof}

We can now answer the local question for all cyclic orders with at most $3$ distinct prime divisors.

\begin{samepage}
\begin{corollary}\label{cor:three-primes}
If $N$ has at most $3$ distinct prime factors, $F_N$ is locally isolated modulo scalars among the complex Hadamard matrices commuting with it if and only if $N$ is squarefree.
\end{corollary}
\end{samepage}
\begin{proof}
At a squarefree order a sequence contradicting isolation, after fixing the scalar and normalizing the small logarithms, gives a nonconstant solution of Proposition~\ref{prop:quadratic}. Theorems~\ref{even-triple} and \ref{odd-triple} exclude this at even and odd orders respectively. Conversely, if $p^2$ divides $N$ the subgroup generated by $N/p$ is totally isotropic. A nonconstant even function of the residue modulo $p$ gives a deformation by Proposition~\ref{prop:axes}.
\end{proof}

\subsection*{A sharp stability estimate}

Isolation has a quantitative consequence. In the following result both norms are Hilbert-Schmidt norms, and the entries of $C$ have the correct absolute value but its rows need only be approximately orthogonal.

Thus, given a matrix with the prescribed entry moduli, we can estimate its distance to the scalar multiples of $U$ by measuring $2$ errors. The off-diagonal entries of $CC^*$ measure the failure of row orthogonality, and $CU-UC$ measures the failure of commutation.

\begin{samepage}
\begin{corollary}
Let $U$ be a normalized Fourier matrix of order $N>1$, either cyclic and squarefree with at most $3$ prime factors, or associated to the usual dot product on $\mathbb Z_3^2$. There are constants $c,\rho>0$ such that every matrix $C$ with $|C_{ij}|=N^{-1/2}$ and $\|C-U\|<\rho$ satisfies
$$\min_{|\lambda|=1}\|C-\lambda U\|\le c\left(\|CC^*-I\|+\|CU-UC\|\right)^{\frac{1}{2}}$$
in the Hilbert-Schmidt norm. For a cyclic squarefree order $N>1$ with any number of factors, and $(R_\tau C)_{xy}=C_{\tau y,\tau x}$ with $\tau^2=1\ (N)$, the corresponding estimate is
$$\min_{|\lambda|=1}\|C-\lambda U\|\le c\left[\left(\|CC^*-I\|+\|CU-UC\|\right)^{\frac{1}{2}}+\|C-R_\tau C\|\right].$$
The exponent $1/2$ is the largest possible in both estimates, even for unitary $C$.
\end{corollary}
\end{samepage}
\begin{proof}
Otherwise there is a sequence approaching $U$ with both errors little-oh of the squared distance to the scalar orbit. Multiply by a scalar tending to one to fix the entry at $(0,0)$. Write $C=U\circ e^{i\delta A_\delta}$ with $\delta$ the norm of the small real phase array and $\|A_\delta\|=1$. The distance to the scalar orbit is at most $\delta/\sqrt N$, so the $2$ errors are $o(\delta^2)$. Extract a converging subsequence of the $A_\delta$. The first order equations of Proposition~\ref{prop:quadratic} hold in the limit. With $X=CU^*$ we have
$$XX^*=I+o(\delta^2),\qquad X^*U=UX^*+o(\delta^2).$$
These are exactly the $2$ identities used in Proposition~\ref{prop:quadratic}, now with errors vanishing after division by $\delta^2$. Hence the same quadratic equations hold. In the first case their solutions are constant by the proofs above. In the second case failure of the estimate additionally gives $\|C-R_\tau C\|=o(\delta)$. Since $R_\tau U=U$, the limiting array is reflection invariant by the first order expansion. Proposition~\ref{reflected} forces it to be constant as well. Both conclusions contradict norm $1$ and vanishing at the origin.

For sharpness take any nonconstant real even $g$ and use the phases $t(g(x)+g(y))$. For the second estimate take $g$ to be the indicator of zero, so the reflection error vanishes identically. These phases preserve unitarity, and the derivative of the commutator vanishes by Proposition~\ref{prop:count}. Thus its norm is $O(t^2)$. $2$ entries with distinct phase velocities show that the distance to the scalar orbit is bounded below by a positive multiple of $|t|$ for small $t$. This excludes every larger exponent.
\end{proof}

\section{The problem at order 210}

The first squarefree order with $4$ prime factors is $210=2\cdot3\cdot5\cdot7$. How could a deformation start here? We will see that some Fourier coefficient must involve all $4$ primes. Moreover, changing signs at the odd primes must mix different symmetries in a rather precise way.

Throughout this section we study the real Fourier coefficients $a(u,v)$ of Proposition~\ref{prop:quadratic}, supported on $\beta(u,v)=1$, invariant under the quarter-turn and satisfying the quadratic equations there. We set $a(0,0)=0$, since this coefficient always has weight zero. At each prime a mode uses the first axis, the second axis or neither. Its support is the set of primes used, and its placement specifies the axis at each of them. By an overlap we mean an output having both entries nonzero at the prime in question. Then both inputs use this prime, on complementary axes.

For instance at $210$ we can use the first axis at $3,5$ and the second at $7$, with neither at $2$. This describes a placement, leaving the nonzero values of the frequencies unspecified. To obtain an output with both coordinates nonzero at $3,5,7$ from this input, its partner must use the second axis at $3,5$ and the first at $7$. This is how the list of products in a single quadratic equation becomes much shorter.

\begin{samepage}
\begin{proposition}\label{thin-odd-support}
At squarefree order every nonzero solution uses at least $3$ odd primes in some mode. If $3$ is the maximum, each triple occurring in a support also occurs together with the factor $2$.
\end{proposition}
\end{samepage}
\begin{proof}
The first assertion follows from Theorems~\ref{odd-triple} and \ref{even-triple}, since at odd order the proof works on each maximal support. For the second, prescribe overlaps on the $3$ primes and zero elsewhere. If the factor $2$ never occurs over this triple, only the odd $3$-prime equations remain, which already exclude the triple.
\end{proof}

Changing the signs of both frequencies at a single odd prime preserves our equations. A parity specifies evenness or oddness at each prime. Since total inversion acts trivially, the possibilities at $2pqr$ are
$$1,\qquad pq,\qquad pr,\qquad qr,$$
where $pq$ means odd at $p,q$ and even at $r$. For instance, take $210$ and write $p=3,q=5,r=7$. Fix an axis and a nonzero frequency at each odd prime. The coefficient is unchanged when we reverse all $3$ signs, so it suffices to keep the sign at $3$ positive. For a fixed choice at $2$, the $4$ coefficients take the form
$$\begin{array}{c|rrrr}
(\text{sign at }5,\text{sign at }7)&1&pq&pr&qr\\
\midrule
(+,+)&1&1&1&1\\
(+,-)&1&1&-1&-1\\
(-,+)&1&-1&1&-1\\
(-,-)&1&-1&-1&1
\end{array}$$
in the following sense. Each row, multiplied by the column of the $4$ parity components, gives the coefficient for the indicated signs. We recover the $4$ components by applying the transpose of this Hadamard matrix and dividing by $4$.

This simple change of basis is useful because a product of $2$ characters is again a character. The quadratic equation for the constant character now involves the squares of all $4$ components. A solution cannot in general be projected onto a single component. We will first explain how the signs restrict a counterexample at odd order, and then return to the extra choices at $2$.

\subsection*{2 restrictions at odd order}

Fix a nonempty maximal support and at each of its primes fix a pair of opposite nonzero frequencies. We allow all choices of signs and all placements. Recall that in Lemma~\ref{binary-cube} we put the first prime on the first axis, using rotation, and record the other axes by bits.

\begin{samepage}
\begin{theorem}\label{two-odd-parities}
At odd squarefree order, if any coefficient on this set is nonzero, at least $3$ parities occur. Moreover, group the primes whose choices of axis agree up to a fixed reversal throughout the occupied placements. There must be at least $4$ groups.
\end{theorem}
\end{samepage}
\begin{proof}
For at most $2$ parities the quotient of their characters has the form $(-1)^{\lambda(x)}$ on sign choices $x$, with $\lambda$ binary linear. Within each fibre of $\lambda$ the coefficients agree up to prescribed signs. Carry these linear equations through the number field argument of Lemma~\ref{binary-cube}. The signs disappear in characteristic $2$, giving
$$a_b(x)=c_b+L_b\lambda(x).$$
For $\lambda\ne0$ the coefficient of $\lambda(x)$ in the reduced equations gives
$$\sum_{d:\lambda(d)=0}k_d L_{r+d}^2=0.$$
Indeed the common translation of both arguments drops out. We may arrange that the sum of this restricted kernel is nonzero. The sums on the $2$ cosets add to $\sum_d k_d\ne0$, and we can interchange them by inverting one root $z_j$ for which $\lambda(e_j)=1$. This translates the kernel by $e_j$. Make the corresponding cyclotomic automorphism before reduction, extending to the number field of the solution and then normalizing at the chosen prime. The restricted convolution is thus invertible, so $L=0$. The constant case, including $\lambda=0$, is excluded by convolution with the full kernel.

For the other assertion retain all zero placements in the reduction. Choose an occupied placement $b_0$. Every occupied placement belongs to $b_0+L$, where $L$ consists of bit vectors constant within each group and zero on the group of the first prime. This space is closed under coordinatewise multiplication. In the cube equations put $r=b_0+R$ with $R\in L$. Only $d\in L$ contribute. With $B=R+d$ we have
$$rd=b_0B+b_0R+Rd.$$
Translate $x$ by $b_0R$ and set $a'_B(x)=a_{b_0+B}(x+b_0B)$. On each coset of $L$ we obtain exactly the smaller cube equations, since the $2$ shifts are now $Rd$ and $Rd+d$. Each root is replaced by the product of the roots in its group. These products have pairwise coprime odd orders greater than $1$. The proof of Theorem~\ref{odd-triple} excludes at most $3$ groups, whereas at least one coset still carries a nonzero coefficient.
\end{proof}

For example, at $1155=3\cdot5\cdot7\cdot11$ no $2$ primes in an occupied maximal support can always use the same axis. They cannot always use opposite axes either. Indeed in either case they would form a single group, leaving at most $3$ groups.

We will also need a matrix from the same calculation. Number the active odd primes starting at zero. Write $P_j$ for the arguments of the self-pairings of the chosen frequencies. Prescribe these frequencies in the first output entries and their multiples by $s_j=\pm1$ in the second, with $s_0=1$. Let $b$ index the primes using the second axis in the input anchored at zero. Put
$$A=\sum_{j\notin b}s_jP_j,\qquad B=\sum_{j\in b}s_jP_j,\qquad
 W_{sb}=2-\cos A-\cos B,\qquad D_{sb}=\cos A-\cos B.$$
Both $2W$ and $2D$ reduce at $2$ to a nonzero row factor times $k_{e+b}$, where $s_j=(-1)^{e_j}$, by Lemma~\ref{binary-cube}. In particular both matrices are invertible even after arbitrary entrywise sign changes. The same holds for any $2$ rows and $2$ columns obtained by varying the same single bit on both sides. Indeed the reduced submatrix after row scaling has diagonal $k_d$ and off-diagonal $k_{d'}$ with $d\ne d'$.

At odd squarefree order we can also exclude a nonzero solution whose absolute values on largest supports are invariant under the separate sign changes. After rotation the $2$ inputs at the above output have the same placement and absolute frequencies. The equations therefore apply $W$ with individual signs to the squares of the coefficients, forcing all these squares to vanish.

\subsection*{What full overlaps tell us}

We return to the binary coordinate. For any fixed choice at the odd primes we have just $3$ coefficients to keep together. It is convenient to regard them as a vector. When we multiply $2$ such expansions the binary output has $4$ possibilities, including the forbidden position $(1,1)$. We write down the bilinear forms for these $4$ outputs separately.

Let $N=2pqr$ with $p,q,r$ distinct odd primes. We call a mode full if it uses all $3$ odd primes. Here and below the notation $pq$ for a character refers to a sign change rule. A full mode with this parity can still depend on the frequency at $r$, provided it is even in that frequency. For each such choice of odd frequencies and axes write $z=(z_0,z_1,z_2)$ for the coefficients at $(0,0),(1,0),(0,1)$ in the factor $2$. With the second input recorded after inverse rotation, the first $3$ outputs at $2$ use the forms
$$F(z,w)=z_0w_0+z_1w_2+z_2w_1,\qquad G(z,w)=z_1w_0+z_0w_2,\qquad G^{\mathsf t}.$$
Their common weight is $W_{sb}$. The last output $(1,1)$ uses the diagonal weights $2+D_{sb},2-D_{sb}$ on the last $2$ components. These are precisely the $2$ ordered weights computed in Theorem~\ref{even-triple}. Write $F(z)=F(z,z)$ and similarly for the other forms.

\begin{samepage}
\begin{lemma}\label{separate-parity}
Fix the absolute frequencies at all $3$ odd primes. If only one parity occurs across the placements, every vector has the form $(\pm\sqrt2 c,c,-c)$, allowing $c=0$.
\end{lemma}
\end{samepage}
\begin{proof}
In the completely even case use equal signs. The $2$ positive diagonal weights force the last $2$ components to vanish, then $F$ eliminates the first. Otherwise take parity $pq$ and anchor at $p$. After a common row sign the product sign is $\varepsilon_b=(-1)^{\mathbf{1}_{q\in b}}$ by inverse rotation. Thus $W$ kills both lists $\varepsilon_b F(z_b),\varepsilon_b G(z_b)$. Each vector therefore has the stated form or is supported on just one of the last $2$ coordinates.

Put $u_b=\varepsilon_b(z_{b,1}^2-z_{b,2}^2)$ and $v_b=\varepsilon_b(z_{b,1}^2+z_{b,2}^2)$. The last output reads $Du+2\mathbb I_4\sum_b v_b=0$. Writing $P,Q,R$ for the $3$ angles and equating coefficients of $s_q,s_r,s_qs_r$ gives
$$u_{\{r\}}=-\cos R\,u_\emptyset,\qquad
u_{\{q\}}=-\cos Q\,u_\emptyset,\qquad
u_{\{q,r\}}=\cos P\,u_\emptyset.$$
The cosines are nonzero. Thus if $u\ne0$ all $4$ vectors are supported on single coordinates and $v_b=\pm u_b$. But after doubling the last equation its matrix still reduces to $2D$ modulo $2$, a contradiction.
\end{proof}

Suppose at most $2$ parities occur on the chosen triple. Choose $2$ characters, allowing one component to be zero. After relabeling, their quotient is $qr$. At fixed absolute frequencies anchor at $q$. For each placement let $X,Y$ be the $2$ parity vectors at the chosen representatives.

\begin{samepage}
\begin{lemma}\label{mixed-forms}
At each placement we have $F(X,Y)=G(X,Y)=G(Y,X)=0$. If in each placement the last $2$ coordinates of $X,Y$ lie on a common line other than a coordinate axis, then $F$ and $G$ vanish on each vector separately. The line can vary with the placement.
\end{lemma}
\end{samepage}
\begin{proof}
Write $s,t$ for the products of the output signs at $r,p$ and $i,j$ for the bits specifying second-axis placement there. Keep the first signs positive. For the first character, odd at $r,p$ according to bits $e,f$, the product sign is $s^et^f(-1)^{ei+fj}$. The relative sign for the second character has product $s(-1)^i$ between inputs.

Extract the part odd under simultaneous reversal at $r$, thus retaining exactly the mixed terms. For $F,G+G^{\mathsf t}$ these survive only when $s(-1)^i=1$, and for $G-G^{\mathsf t}$ only when $s(-1)^i=-1$. Thus for fixed $s$ just one $i$ contributes. Varying $t$ gives the invertible $2$-column submatrix of $W$ above, up to signs, since the relative signs at $r$ are independent of $j$. This proves the mixed identities.

Under the line hypothesis write $X=(a,b,\rho b)$ and $Y=(c,d,\rho d)$ with $\rho\ne0$. For $\rho\ne\pm1$ the $2$ $G$ identities give $ad=bc=0$ and $ac+2\rho bd=0$ forces one vector to vanish. For $\rho=-1$ the vectors are proportional, so if both are nonzero then $F,G$ vanish on each. For $\rho=1$ the forms $J_\pm=F\pm(G+G^{\mathsf t})/\sqrt2$ have diagonal values $(a\pm\sqrt2 b)^2$ and $(c\pm\sqrt2 d)^2$. Their mixed values vanish, so for each sign at most one square is nonzero.

Thus in all cases for either $J_\pm$ there is at most one nonzero diagonal value per placement. The $4$ equations use $W$ with individual signs, hence all values vanish. This gives the assertion.
\end{proof}

In particular the line hypothesis forces opposite last coordinates, by $a^2+2\rho b^2=a(1+\rho)b=0$. We now explain how this local constraint propagates to smaller supports. The $2$ ways of choosing $2$ characters require different arguments.

\subsection*{2 parities with a common odd factor}

\begin{samepage}
\begin{theorem}\label{two-even-parities}
Suppose only $pq,pr$ occur at $2pqr$. If $z_1+z_2=0$ on every full mode, the solution is zero.
\end{theorem}
\end{samepage}
\begin{proof}
Every term uses $p$ and at least one of $q,r$. Let $B_1,B_2$ be the real functions on the odd physical coordinates given by the last $2$ components at $2$. Lemma~\ref{lem:nonoverlap} says that $B_1B_2$ has zero projection onto frequencies with no overlap. Fix the $2$ physical coordinates at $p$ to be $(w,0)$ and denote the resulting functions by $f_1,f_2$, with arguments $x,y$ at $q$ and $s,t$ at $r$. Then $f_1f_2$ still has zero projection onto frequencies with no overlap at $q,r$. Indeed projection at $p$ keeps products on equal axes, and terms on the second axis vanish at zero by oddness.

We can similarly take any output at $q,r$ in the last equation at $2$, projecting at $p$ before evaluating at $(w,0)$. Equal axes contribute no pairing at $p$. Also, for inputs with opposite last coordinates $(c,-c),(c',-c')$, the $2$ weights always add to $4$. Their total contribution before rotating the second input is $-4cc'$ when we order the inputs by their axes at an overlap.

\smallskip
\noindent\emph{One missing prime.}
Let $i$ be a pair of nonzero first frequencies at $p,q$. Write $v_i$ for the last $2$ coordinates when $r$ is absent, and $X_i(a),Y_i(a)$ for those with $a\ne0$ on the first or second axis at $r$. We claim that
$$v_{i,1}+v_{i,2}=0\qquad\text{for every }i.$$
To prove it we use the form $J(z,v)=z_1v_1-z_2v_2$.

In an output overlapping at $p,q$, take the first pair of frequencies to be $i$ and the second to be an arbitrary such pair $j$. Reverse just the second frequency at $p$. The second summand, oriented by rotation to record its coefficient, changes sign. After removing that sign and subtracting, the only surviving placement at $q$ is the one taking it in the first entry with $p$. Indeed with no overlap at $r$ the placements use the angles $(P+Q,0)$ and $(P,Q)$ in the $2$ weights at output $(1,1)$ at $2$. Here $P,Q$ are the angles for the pairings between $i$ and $j$ in their respective factors. Changing $P$ to $-P$ gives a nonzero cosine difference just in the first placement. The $2$ changed weights have opposite differences, giving precisely $J$.

For the output zero at $r$ we thus obtain $J(v_i,v_j)=0$. Indeed all terms with both $r$ frequencies nonzero vanish separately in $J$ by the hypothesis on full odd supports. For $a\ne0$ the $2$ outputs $(a,0),(0,a)$ at $r$ similarly give
$$\begin{aligned}
 J(X_i(a),v_j)+J(v_i,Y_j(-a))&=0,\\
 J(Y_i(a),v_j)+J(v_i,X_j(a))&=0.
\end{aligned}$$
The signs come from recording the second summand by the inverse quarter-turn, which takes $(a,0)$ to $(0,-a)$ and $(0,a)$ to $(a,0)$.

If the claim fails at some $i$, the identities $J(v_i,v_j)=0$ for all $j$ force $v_{j,1}=v_{j,2}=g_j$ everywhere, with at least one $g_i\ne0$. The last $2$ identities then yield
$$X_{j,1}(a)=g_j c_a,\qquad Y_{j,1}(a)=-g_j c_a,\qquad c_{-a}=c_a.$$
Indeed the second identity separates the indices by division by a nonzero $g_i$, and the first gives evenness. Let $c$ be the real function with coefficients $c_a$ and zero mean. At fixed $w$ let $g(x)$ be the physical function obtained from the coefficients $g_j$ at $p,q$, so $g$ is odd in $x$. The entire dependence on $x$ in $f_1,f_2$ is now
$$g(x)(1+c(s)-c(t)),\qquad g(x)(1-c(s)+c(t)),$$
respectively.

Use the equation at fixed $w$ with overlap at $r$ and with zero second output frequency at $q$. Take its even part in $x$. Terms with just one factor depending on $x$ are odd and disappear. Indeed the other factor must then have zero frequency at $q$, so the weights do not depend on the frequency of $x$. The terms with both factors depending on $x$ and overlap at $r$ come from $X,Y$ only. Their $2$ weights add to $4$ as above, so their contribution is $4g(x)^2c(s)c(t)$. More precisely this statement is obtained by inverse Fourier transformation in the $2$ nonzero $r$ frequencies, which already gives the whole product $c(s)c(t)$ since $c$ has zero mean. The other terms are independent of $x$. Choose $w$ with $g$ nonzero. Comparing $x=0$ with any $x$ for which $g(x)\ne0$ gives $c(s)c(t)=0$ for all $s,t$, so $c=0$. In the no-overlap equation, average over $y,s,t$ and again take the even part in $x$. The only term depending on $x$ is now $g(x)^2$, another contradiction. This proves the claim. The same conclusion holds at $p,r$ with $q$ missing.

\smallskip
\noindent\emph{The $4$ placements.}
Write the $2$ functions as
$$\begin{aligned}
 f_1&=g(x)+h(s)+m_1(y)+n_1(t)+A(x,s)+B(x,t)+C(y,s)+D(y,t),\\
 f_2&=-g(x)-h(s)+m_2(y)+n_2(t)-A(x,s)-B(x,t)-C(y,s)-D(y,t).
\end{aligned}$$
Each term has zero mean in each displayed argument. The $1$-variable terms are odd by inversion and oddness at $p$. The signs follow from the claim and the full-support hypothesis. Average over $x,s$ and set $y=t=0$. This average is unchanged by the projection, since the surviving outputs have zero first frequencies at both factors. But $f_2=-f_1$ on this slice. Hence $f_1$ vanishes there, and in particular $A=0$ by its $2$ nonzero frequencies.

Now retain the output $(1,1)$ at $2$ and require overlap at both $q,r$, with no overlap at $p$. Evaluate at $(w,0)$ as above. Both inputs must use $q,r$, with complementary placements. The pair $A,D$ is absent. For $B,C$ the last $2$ coefficient pairs have opposite entries, so once more the weights add to $4$. Thus each product of a Fourier coefficient of $B$ and one of $C$ is zero. For this fixed $w$ we have $B=0$ or $C=0$.

\smallskip
\noindent\emph{Separating the $2$ parities.}
For each of $A,B,C,D$ write subscripts $q,r$ for its components odd in the indicated variable and even in the other. These are the only components, by inversion. The full odd overlap equations imply, at each $w$,
$$\begin{aligned}
 \|A_q\|^2+\|B_q\|^2&=\|C_q\|^2+\|D_q\|^2,\\
 \|A_r\|^2+\|C_r\|^2&=\|B_r\|^2+\|D_r\|^2,
\end{aligned}$$
with uniform squared norms on the $2$ arguments. To verify this, take arbitrary nonzero frequencies $a,a'$ at $p$, and take both frequencies of magnitudes $b,c$ at $q,r$, respectively. Here a magnitude specifies an opposite pair. Vary the $4$ signs at $q,r$ independently. Both vectors are of the form $(z_0,z_1,-z_1)$, so the last output at $2$ uses just the product of the $z_1$ coefficients times $4$, with the second vector recorded after inverse rotation. Extract the product of the $2$ signs at $q$. This keeps exactly the $2$ $q$-odd factors, with a minus sign precisely when the first summand uses the second entry at $q$, as the inverse rotation negates the first entry. Thus the signs on $A,B,C,D$ are $+,+,-,-$. Multiply by $\beta_p(w,a+a')$ and sum over $a,a'$. Each resulting square is the negative of an absolute square, since the original coefficients are real and odd in $a$. Summing over $b,c$ and using Parseval gives the first identity. The second follows by interchanging the factors.

Suppose $C=0$. Since $A=0$, the second identity forces $B_r=0$. In particular $B(x,t)$ is odd in $x$. Set $U(x,t)=g(x)+B(x,t)$. Average $f_1f_2$ over $y,s$. Every nonzero frequency in $x$ of this average vanishes by the no-overlap projection. The only terms depending on $x$ are
$$-U(x,t)^2+(n_2(t)-n_1(t))U(x,t).$$
This expression is constant in $x$ and vanishes at $x=0$. Averaging in $x$ now gives $U=0$ by reality and oddness. Thus $B=0$ and both identities give $D=0$. If $B=0$ first, interchange $q,r$. This proves the vanishing of all $4$ $2$-variable terms for every $w$.

By inversion of the Fourier transform in $w$ and rotation, the factor $2$ is therefore absent on all full modes. Proposition~\ref{thin-odd-support} finishes the proof.
\end{proof}

\subsection*{An even and a signed component}

\begin{samepage}
\begin{theorem}\label{even-and-odd}
Suppose only $1,qr$ occur at $2pqr$. If $z_1+z_2=0$ on every full mode, the solution is zero.
\end{theorem}
\end{samepage}
\begin{proof}
Call the $2$ components even and signed. Fix absolute frequencies on full modes. By Lemma~\ref{mixed-forms} each component has shape $(\pm\sqrt2 c,c,-c)$, since the last entries are opposite also after parity projection. Average the last output at $2$ over the $6$ signs of the $3$ odd overlaps. The $2$ weights add to $4$, so all products involving a signed component average to zero, since the $2$ inputs use complementary signs. The remaining terms are $4$ times the squared amplitudes of the even component. Thus only the signed component remains. Taking equal signs instead, with $q$ anchored, shows that the sums of squared amplitudes in the $2$ placements at $r$ are equal.

\smallskip
\noindent\emph{$2$ odd primes.}
For the pair $p,q$ take equal output signs with zero output at $r$. In the last equation at $2$ the full terms cancel between the $2$ axes at $r$ by oddness there and symmetry of the diagonal forms. The lower terms, supported on $p,q$, are even. The $2$ positive forms $H_+,K$ in Theorem~\ref{even-triple} therefore eliminate their last coordinates. Likewise for $p,r$.

For the pair $q,r$ both parities can occur. Fix nonzero frequencies $u,v$ there. The lower vectors, with $p$ absent, are $x+sy$ at $((u,sv),0)$ and $w+sz$ at $((u,0),(0,sv))$. Thus $x,w$ are even and $y,z$ are signed. To recall the weights, let $Q,R$ be the angles of the $2$ self-pairings. Put
$$\alpha_\pm=1-\cos(Q\pm R),\qquad b=2-\cos Q-\cos R,\qquad D=\cos Q-\cos R.$$
In the first placement $H_\pm$ has diagonal weights $2-\alpha_\pm,2+\alpha_\pm$ on the last pair, and in the second $K$ has weights $2+D,2-D$. Write $C(v)=v_1+v_2$ for the sum of the last entries of a vector. We need
$$C(y)=0,\qquad x_1=x_2=w_1=w_2=0.$$
If no full mode occurs over the chosen magnitudes at $q,r$, the calculation for $2qr$ gives $x=w=0$ and $y_2=-y_1$. Otherwise there are full modes in both placements at $r$ by the equality of sums above.

Here are the additional equations needed in this latter case. Use signs $s,t$ at $r$ in the first and second output entries. Write $X,Y$ for the higher vectors at a fixed nonzero frequency at $p$ in the first and second entries, with positive sign at $r$ in the first placement. Write $X',Y'$ for the analogous vectors in the second placement. All are even in the $p$ frequency. In the equation for $G+G^{\mathsf t}$ at output supported in the first entry at $p$ the higher-higher terms vanish. The part linear in $s,t$ is
$$\alpha_{st}(s X_0+t Y_0)C(x)+b(t X'_0-s Y'_0)C(w)=0.$$
For output supported in the second entry interchange $X,Y$ and $X',Y'$. At $s=t$ the $2$ equations separate the sum for $x$ and the difference for $w$. At $s=-t$ they separate the other $2$ combinations. Since a nonzero higher vector has nonzero initial coordinate, $C(x)=C(w)=0$. The part even under simultaneous sign reversal, divided by $st$, similarly gives
$$\alpha_{st}(X_0+Y_0)C(y)-b(X'_0+Y'_0)C(z)=0.$$
Thus $(X_0+Y_0)C(y)=0$.

At zero output at $p$ the differences of the sign equations in Theorem~\ref{even-triple} still give
$$F(x,y)=G(x,y)=G(y,x)=H_+(x,y)=0,$$
because every higher-higher contribution depends only on $st$. If $C(y)\ne0$ the $2$ $G$ equations first give $x_0=0$. Then $x_2=-x_1$ and the $F,H_+$ equations force $x_1=0$, since the $2$ positive diagonal weights in $H_+$ are distinct. Thus $x=0$. The linear parts in $s,t$ of the last output at $2$, with first-entry frequency at $p$ as above, now give $K(X',w)=K(Y',w)=0$. Since $w_2=-w_1$ and some primed vector is nonzero, both last coordinates of $w$ vanish. The corresponding $F$ equations give $w_0=0$.

Still assuming $C(y)\ne0$, take the even part of the last output with first-entry frequency at $p$ and divide by $st$. All higher-higher terms are independent of $st$ after division, since their opposite coordinates make the weights add to $4$. So are the terms in the second placement, where $K$ is constant. Comparing the $2$ signs gives $(X_1+Y_1)C(y)=0$ from the difference of $H_+$ and $H_-$. Thus $X+Y=0$ for each nonzero frequency at $p$. In the $F$ equations at zero output at $p$, the higher terms in the first placement vanish since $F(X,Y)=-F(X)=0$. After division by $st$ all terms of the second placement are constant. Hence $F(y)=0$ by $\alpha_+\ne\alpha_-$. The same comparison for the last output gives $y_1^2=y_2^2$. This contradicts $C(y)\ne0$.

We have therefore proved $C(y)=0$. Adding the $2$ sign averages for the last output at zero frequency at $p$ gives
$$H_+(x)+H_-(x)+2K(w)=0,$$
since the higher terms have opposite signs and $H_+(y)=H_-(y)$. Hence the even component on this pair also vanishes in the last $2$ coordinates.

\smallskip
\noindent\emph{The last projection.}
On the single factor $q$ the last $2$ coordinates vanish by the positive form at overlap at $q$, with all other odd outputs zero. Indeed for equal nonzero frequencies at $q$ the other odd frequencies of the $2$ summands must be opposite, with no overlap. Let $Z(h)$ denote the signed coefficient vector on these remaining factors, with the first entry used at $q$, and let $R$ be their quarter-turn. Recording the second summand by inverse rotation gives the sum $\sum_h H(Z(h),Z(Rh))$ with the same positive diagonal form $H$ throughout, since the remaining odd pairings are trivial. Here $Z(R^2h)=-Z(h)$ by oddness at $r$ and evenness at $p$. Changing $h$ to $Rh$ negates the sum by symmetry. The even component on larger supports has already vanished in these coordinates. The same holds at $r$.

In $B_1,B_2$ the even terms are now independent of $q,r$. Apply Lemma~\ref{lem:nonoverlap}, averaging over both coordinates at $p$ and using at each of $q,r$ the functional
$$f\to\frac1l\sum_{x\in\mathbb Z_l}f(x,0)-f(0,0),\qquad l=q,r.$$
This kills the even products by constancy and the mixed products by oddness. In the signed products projection kills different axes. Equal second axes give zero by oddness, so only the common first placement at $q,r$ survives. By Parseval its contribution is a sum of products of the last $2$ components. These are nonpositive since $C(y)=0$ and all full modes have opposite last entries. Hence the factor $2$ disappears on full modes in this placement. Equality of the sums of squared amplitudes gives the other placement. Apply Proposition~\ref{thin-odd-support}.
\end{proof}

We can now summarize the restrictions at $210$ and its analogues.
\begin{samepage}
\begin{corollary}\label{parity-lines}
At $2pqr$ there is no nonzero solution of definite parity. If exactly $2$ parities occur, both must occur at some fixed triple of absolute frequencies. Moreover, one can choose a triple and a placement where the pairs $(z_1,z_2)$ obtained by changing signs span the plane or a coordinate axis.
\end{corollary}
\end{samepage}
\begin{proof}
If each triple has at most one parity, Lemma~\ref{separate-parity} gives opposite last entries. The same holds by Lemma~\ref{mixed-forms} if in every placement these pairs lie on a noncoordinate line, since parity projection preserves the line. In either case apply Theorems~\ref{two-even-parities} and \ref{even-and-odd} after relabeling.
\end{proof}

\subsection*{A cubic test and its limitations}

Full overlaps alone cannot settle the question. Fix one pair of opposite nonzero frequencies at each odd prime. Anchor at $p$ and use the parity $pq$ with
$$z_\emptyset=z_{\{q\}}=(\sqrt2,1,-1),\qquad
z_{\{r\}}=z_{\{q,r\}}=0.$$
Extend by rotation and put all other coefficients equal to zero. This is consistent by total inversion. At every full odd overlap the $2$ forms $F,G$ vanish and the last $2$ contributions cancel between placements by their opposite signs. Yet $B_1=-B_2\ne0$, contradicting Lemma~\ref{lem:nonoverlap} upon integration. At $210$ the program \texttt{parity.py} verifies all $256$ full odd overlap equations reached by these $96$ coefficients. Twice the quadratic sum at $(105,105)$ is $-128$.

The next test keeps the terms of degree $3$ in the unitarity equation. We need an identity in the entries of an actual solution before taking limits, since a limiting direction alone comes with no derivative of order $2$ or $3$.

Can we use higher order conditions even without a twice differentiable path? For ordinary deformations see Hopkins and Nicoara \cite{obstruction}. Return to a cyclic squarefree order and a sequence $U\circ E$ of flat unitaries commuting with the normalized Fourier matrix $U$, where $E=e^{itA_t}$ entrywise, $A_t$ real, $t\to0^+$ and $A_t\to A$. Write $a$ for the Fourier coefficients of $A$.

\begin{samepage}
\begin{proposition}\label{cubic-lift}
For $j=(u_j,v_j)$ put $b_j=\beta(u_j,v_j)$ and call $j$ allowed when $b_j=1$. Define
$$d_j=\sum_{k+l=j}a_k a_l,\quad h_j=\sum_{k+l=j}\beta(v_k,u_l)a_k a_l,\quad
 D_j=\begin{cases}
 -\frac{d_j}{2}&b_j=1,\\[3pt]
 \frac{b_jd_j-h_j}{1-b_j}&b_j\ne1 .
 \end{cases}$$
Then the cubic equation
$$\sum_{i+j=s}a_i\left((\beta(v_i,u_j)b_j-1)\overline{D_j}
 +(1-\beta(v_j,u_i))D_j\right)=0$$
holds at every allowed frequency $s$.
\end{proposition}
\end{samepage}
\begin{proof}
Let $f$ be the Fourier coefficients of $E-1$. Commutation gives simultaneous inversion, so conjugation becomes coefficientwise. Under $\mathcal L(E)=(U\circ E)U^*$ multiplication becomes convolution $*_\beta$ with weight $\beta(v_i,u_j)$, and the adjoint becomes $(f^\#)_j=b_j\overline{f_j}$. Thus the equations of flatness and unitarity read
$$f+\bar f+f*\bar f=0,\qquad f+f^\#+f*_\beta f^\#=0,$$
with $*$ ordinary convolution. Since $f/t\to ia$, eliminating $\bar f_j$ gives $f_j/t^2\to D_j$ at forbidden indices. At allowed indices use the actual imaginary part $k_j(t)=\operatorname{Im}\left(f_j\right)/t$ and set $k_j(t)=0$ elsewhere. The ordinary equation determines the real part, giving
$$f=it k(t)+t^2D+o(t^2),\qquad k(t)\to a.$$
At allowed outputs the linear terms agree. $2$ allowed inputs giving such an output have trivial twist, since nonzero inputs on different axes at any prime give a forbidden sum. The terms quadratic in $k(t)$ therefore agree exactly. Subtract and divide by $it^3$ to obtain the formula, with no rate assumption on $k(t)\to a$.
\end{proof}

At $210$, with the representatives of \texttt{parity.py}, add $\tau$ times the indicator of the quarter-turn orbit of $(30,21)$ to our example, for real $\tau$ and $\beta(x,y)=e^{2\pi ixy/210}$. All full odd overlaps persist since both added coordinates vanish modulo $3$. At $(35,54)$ the program \texttt{cubic.py} finds exactly one added mode in each contributing triple. Modulo $2521$ it sends a primitive $840$th root to $38$, hence $\sqrt2$ to $1046$ and the basic $210$th root to $269$. All denominators remain units. The substitution $\overline D_j=-d_j-D_j$ holds even here since $b_j\overline h_j=h_j$ by interchanging allowed inputs. The coefficient of $\tau$ reduces to $2271$, hence is nonzero. This separates the cubic test from full overlaps alone. Whether it gives information beyond the complete quadratic system remains open.

\begin{samepage}
\begin{question}
Is $F_N$ locally isolated up to scalars in its Hadamard commutant at every squarefree order $N$ with at least $4$ prime factors?
\end{question}
\end{samepage}

For $4$ odd factors the first case is $1155$. On a maximal support using all $4$ primes Lemma~\ref{binary-cube} gives $64$ equations in $64$ unknowns. Each function on the $8$-point cube arising in that reduction has zero sum, hence degree at most $2$. The argument for $3$ primes used the stronger property that all these functions were affine. The difference is already visible on a single cube.

\section{Computational checks}

The programs and reference outputs are available on the authors' GitHub pages and on Zenodo. From \texttt{code4-5-6} run \texttt{python3 check.py} with Python 3.10 or later and assertions enabled. Only the standard library is needed.

For the first order count in Section 2, \texttt{algebra.py} forms the actual quarter-turn orbits. For the algebra in Section 5 and its dephased version in Section 7, it computes the Fourier projections over a finite field containing the required roots of unity and checks ranks, overlaps and the resulting dimensions. These are exact checks in the indicated examples. The program also counts the free subblocks after freezing the axes and verifies the cross product calculation of Theorem~\ref{thm:exact}. The proof over the complex numbers is independent of these checks.

The program \texttt{check.py} runs the $8$ Python checks, including the comparison with the archived CUDA output. The program \texttt{branches.py} enumerates the choices of Section 3 on rectangle orbits and joins equal phase variables. It counts the surviving classes before and after the axes are frozen, for $N=2,3,4,7,8,9,16,25,27$. This checks the small cases of Section 6 without using the refinement procedure to enumerate the choices.

For Proposition~\ref{reflected}, \texttt{reflections.cu} ran with CUDA 12.9 on a GeForce RTX 3050 Laptop GPU. The log \texttt{reflections.txt} counts the selected pairs and records the number of failures of the mate and weight tests. Run \texttt{python3 reflections.py} to verify the counts without CUDA.

Run \texttt{python3 cubic.py} in the same directory as \texttt{parity.py} for the lifted test in Section 11. It checks the primitive root, the denominators, the $2$ equations defining the lift and the degree of the orbit parameter at the specified output. Compare \texttt{cubic.txt}. Only nonzero residues are used to prove nonvanishing.

The program \texttt{quadratic.py} enumerates the supported decompositions of Sections 8-9 using arithmetic in the prime fields. It checks the axis and mixed contributions for $4$ products of distinct primes and both signs in the order $9$ calculation.

\begin{samepage}
The program \texttt{cube.py} checks the bilinear forms in Theorem~\ref{even-triple} from the $2$ ordered weights. It also checks the $3$ binary linear forms in Theorem~\ref{odd-triple} and the identities for the cyclotomic weights by formal Laurent polynomial arithmetic in characteristic $2$. The program \texttt{parity.py} sums the ordered products of the $96$ coefficients in the order $210$ example, using only $(\sqrt2)^2=2$ and $\zeta_{210}^{105}=-1$.

The program \texttt{tiles.py} lists residue tilings independently of the counting formulas in Section 7. It forms the actual orbits and tests inclusion of their spaces by comparing sets of cells. It checks the binary counts through depth $4$ and the odd counts through depths $3$ and $2$ for $p=3,5$, respectively. The proofs of the results do not depend on these runs.
\end{samepage}

\medskip
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{document}